\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=0.92in]{geometry}
\usepackage{fancyhdr}

\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{orcidlink}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.6ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\one}{\mathbf 1}
\newcommand{\SG}{\mathfrak S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\R}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\al}{\alpha_0}

\title{Signed Composite Correlations and the\\Parity Problem in Binary Goldbach}
\hypersetup{pdftitle={Signed Composite Correlations and the Parity Problem in Binary Goldbach},pdfauthor={Muhamad Wakid},pdfsubject={Analytic number theory}}
\author{Muhamad Wakid~\orcidlink{0009-0008-6274-778X}}
\date{Paper II \enspace$\cdot$\enspace Revised December 2026}

\begin{document}
\maketitle
\thispagestyle{fancy}
\begin{abstract}
Let $R_w(N)$ count prime pairs $p+q=N$ with weight $w(p/N)\log p\log q$, where $w$ is smooth,
nonnegative, nonzero and compactly supported in $(1/3,1/2)$. We construct a signed weight $E$
on squarefree composites with an even number of prime factors. For all sufficiently large even
$N$, with $x=(\log\log N)/\log N$ and $\SG(N)$ the Goldbach singular series, we prove
\[
 \sum_{\substack{n+m=N\\(n,N)=1}}w(n/N)E(n)E(m)
 =R_w(N)+O_w\!\left(\SG(N)N x^{3/2-\sqrt2}\right).
\]
We also bound the absolute contributions from small prime factors and long factor lists.
The companion preprint \emph{Central M\"obius Divisor Sums and the Square-Root Transition in
Goldbach's Problem} yields the sharper factor $x^{\delta_F}(1+\log(1/x))^{-3/2}$,
where $\delta_F=1-(1+\log\log 2)/\log 2$. On $X<N\le2X$ the error is
$O(X(\log X)^{-A})$ outside $O(X(\log X)^{-B})$ exceptions for any fixed $A,B>0$.
The absolute mass of negative terms, divided by the Goldbach main term, tends in
density to a constant exceeding $2.0068$.

Splitting off a prime gives a pointwise estimate for $\Lambda+E$ with an independent
interval for each cofactor. For $1/2<b<1$ a nonnegative weight removes every prime
pair while preserving this estimate and prescribed divisor tests of product level $X^b$
for almost all even $N$. The separate estimates for $\Lambda$ and $E$ hold for almost all
even $N$ and both fail under this change of weight. We also determine the minimum absolute
cost of a cube-root factorization restriction for divisor polynomials of fixed degree.
A uniform positive lower bound for the signed correlation remains open.
\end{abstract}

{\small\noindent\textit{MSC2020.} Primary 11P32, Secondary 11N35, 11N37, 11N25, 11L05.

\noindent\textit{Keywords.} Binary Goldbach problem, M\"obius divisor sums, sieve parity, Kloosterman
fractions, almost primes.\par}

\setlength{\abovedisplayskip}{6.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6.5pt plus 2pt minus 2pt}
\section{Introduction}\label{sec:intro}
\subsection{The Signed Correlation}
Pairing complementary divisors at $\sqrt j$ determines the truncated logarithmic
M\"obius sum when $j$ is squarefree with an odd number of prime factors. For even
factor counts it leaves a signed weight. We relate its additive correlation to the
weighted Goldbach count.

Fix a sufficiently large even $N$ and a nonzero $0\le w\in C_c^\infty((1/3,1/2))$.
Put $L=\log N$, $\ell=\log L$, $c_w=\int_{\mathbb R} w(x)\dd x$ and
\begin{equation}\label{eq:mainterm}
 \SG(N)=\prod_{p\mid N}\frac p{p-1}
 \prod_{p\nmid N}\left(1-\frac1{(p-1)^2}\right),\qquad
 M=M(N)=c_w\SG(N)N .
\end{equation}
For primes $p,q$ and positive integers $n,m$, write
\begin{align}
 R_w(N)&=\sum_{\substack{p+q=N\\p,q\ {\rm prime}}}w(p/N)\log p\log q,\label{eq:Rw}\\
 C(U,V)&=C_w(U,V)=\sum_{\substack{n+m=N\\(n,N)=1}}w(n/N)U(n)V(m).
 \label{eq:C}
\end{align}
Interchanging the arguments replaces $w$ by $w^\vee(x)=w(1-x)$. The pointwise
estimates hold in both orientations. We often suppress $N$.

Write $\mu,\Lambda,\varphi,\tau,\omega$ for the M\"obius function, von Mangoldt function,
totient, divisor count and number of distinct prime factors. Let $P^-(j)$ be the least
prime factor, $P^-(1)=+\infty$, $\rad(j)=\prod_{p\mid j}p$, $\one$ an indicator,
$x_+=\max(x,0)$, $\log_+ x=(\log x)_+$ and $e(t)=\exp(2\pi it)$. Define
\begin{equation}\label{eq:E}
 F_D(j)=\sum_{d\mid j}\mu(d)\log_+(D/d),\quad
 F(j)=F_{\sqrt j}(j),\quad
 E(j)=\mu^2(j)\big(2F(j)-\Lambda(j)\big).
\end{equation}
For squarefree $j>1$, the full sum $\sum_{d\mid j}\mu(d)\log(\sqrt j/d)$ equals $\Lambda(j)$. In the
part $d>\sqrt j$ change $d$ to $j/d$ and use $\mu(j/d)=\mu(j)\mu(d)$. Thus
\begin{equation}\label{parity}
 \Lambda(j)=(1-\mu(j))F(j).
\end{equation}
Hence $E$ is supported on squarefree composites with an even number of prime factors.
For primes $p<q$ we have $E(pq)=2\log p$. At length four $E\le0$, and at length
six both signs occur on open sets of factor proportions (Section~\ref{sec:shapes}).

Let $P,D$ be the absolute masses of the positive and negative terms of $C(E,E)$,
respectively. Thus $P-D=C(E,E)$ and $P+D=C(|E|,|E|)$. Subscripts $k,\eta$ impose
$\omega(nm)\le k$ and $P^-(nm)>N^\eta$. Put $a(r)=3/2-\sqrt2\,r$ and $\al=a(1)$.
\begin{theorem}[Signed transfer and truncation]\label{th:transfer}
For every sufficiently large even $N$,
\begin{align}
 P-D&=R_w(N)+O_w\big(M(\ell/L)^{\al}\big),\label{signeq}\\
 P+D&\ll_w M.\label{absbasic}
\end{align}
For $1<r<3/(2\sqrt2)$, $k\ge1$ and $0<\eta\le1$, uniformly,
\begin{equation}\label{trunc}
 0\le (P-P_{k,\eta})+(D-D_{k,\eta})
 \ll_{r,w}M\big(r^{-k}+\eta^{\al}\big).
\end{equation}
\end{theorem}

Proposition~\ref{prop:sharp} improves the error factor in~\eqref{signeq} to
$\Phi(\ell/L)$, where $\Phi(x)=x^{\delta_F}(1+\log(1/x))^{-3/2}$.
This refinement uses~\cite[Theorem~1.4]{W}. The proof of Theorem~\ref{th:transfer}
is independent of that result. Estimating the two tails separately
makes the exponent of $\eta$ in~\eqref{trunc} independent of $r$. Thus for any
fixed tolerance in units of $M$ we may retain finitely many factor counts and
impose a fixed power lower bound on all prime factors, though $k$ may be large.
\subsection{The Cofactor Sum}
For $K\ge1$ define
\begin{equation}\label{eq:TK}
 Y_K(j)=\sum_{\substack{k\mid j\\ k<K}}\mu(j/k)\log(K/k),
 \qquad T_K(N)=\sum_{p<N}w(p/N)\log p\,Y_K(N-p).
\end{equation}
For $j>1$ subtracting the full logarithmic divisor sum from the truncated one gives
\begin{equation}\label{eq:YK}
 Y_K(j)=F_{j/K}(j)-\Lambda(j).
\end{equation}
The square-root transition formula of~\cite[Corollary 1.3(ii)]{W} gives
\begin{equation}\label{eq:prior}
 R_w(N)=M-T_{\sqrt N}(N)+O_w\big(M(\ell/L)^{\al}\big).
\end{equation}
Section~\ref{sec:signed} gives a direct proof at this precision. Combining~\eqref{eq:prior}
with~\eqref{signeq} gives
\begin{equation}\label{eq:bridge}
 T_{\sqrt N}(N)=M-C(E,E)+O_w\big(M(\ell/L)^{\al}\big).
\end{equation}

\begin{corollary}\label{co:target}
The following three assertions are equivalent for the fixed weight $w$.
\begin{enumerate}[label=(\roman*),nosep]
\item $\liminf_{2\mid N,\,N\to\infty} R_w(N)/M(N)>0$.
\item For some $\delta>0$, $T_{\sqrt N}(N)\le(1-\delta)M(N)$ for every sufficiently large even $N$.
\item There are $k_0\ge1$, $\eta_0>0$ and $\delta'>0$ such that for every $k\ge k_0$ and $0<\eta\le\eta_0$,
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{P_{k,\eta}-D_{k,\eta}}{M(N)}
 \ge\delta'.
\]
\end{enumerate}
\end{corollary}
\begin{proof}
The first two assertions are equivalent by~\eqref{eq:prior}. Fix an admissible $r>1$. By
\eqref{signeq} and~\eqref{trunc}, the lower limits in (i) and (iii) differ by at most
$O_{r,w}(r^{-k}+\eta^{\al})$. First choose $k$ sufficiently large and then $\eta$ sufficiently small.
\end{proof}

\subsection{Distribution after Splitting Off a Prime}
For $a\ge2$ and prime $p$ write $L_a(p)=E(ap)/\omega(ap)$. For a set $\mathcal J$ of such cofactors define
\begin{equation}\label{sw:norm}
 \Dcal_{\mathcal J}(V;v)=\sum_{a\in\mathcal J}\sup_I
 \left|\sum_{\substack{p\in I,\ ap<N\\p\ {\rm prime},\ (ap,N)=1}}
 w(ap/N)L_a(p)\big(V(N-ap)-v\SG(N)\big)\right|.
\end{equation}
Set $L_1(p)=0$ by convention. Write $\Dcal$ when all $a\ge2$ occur. The intervals $I$ may be chosen separately for each cofactor. We
also consider the expression with $|L_a(p)|$ in place of $L_a(p)$. Set
\begin{equation}\label{eq:AH}
 E_j=E\one_{\omega=j},\qquad A=E_2+E_4,\qquad H=E-A,\qquad
 t=2\log2+\frac32\zeta(3)-\frac{\pi^2}3\log2,\qquad h=1-t.
\end{equation}

\begin{theorem}[Pointwise and almost-all estimates]\label{th:switch}
For each $0<\epsilon<\al$ and every sufficiently large even $N$,
\begin{equation}\label{sw:pointwise}
 \Dcal(\Lambda+E;2)\ll_{w,\epsilon} M L^{-\al+\epsilon}.
\end{equation}
Fix also $\xi,D_0>0$. For all sufficiently large $X$, outside a set of $O_{w,\epsilon,\xi,D_0}(X/(\log X)^{D_0})$
even integers $N\in(X,2X]$, we have simultaneously
\begin{align}
 \Dcal(E-\Lambda;0)&\ll_{w,D_0} M(\ell/L)^{\al},\label{est:diff}\\
 \Dcal(\Lambda;1)+\Dcal(E;1)&\ll_{w,\epsilon,D_0} M L^{-\al+\epsilon},\label{est:separate}\\
 \Dcal(\Lambda;1)+\Dcal(A;t)+\Dcal(H;h)&<\xi M.\label{sw:almostrow}
\end{align}
All bounds hold in either orientation and for both versions of the coefficient.
\end{theorem}

One exceptional set suffices by taking the union over both orientations and coefficients.
In~\eqref{sw:pointwise} the intervals may vary with both $a$ and $N$.
For $A$ and $H$ separately, \eqref{sw:almostrow} gives any fixed tolerance without a rate.
\subsection{A Joint Test of the Two Estimates}
Multiply the summand of $C(U,V)$ by a symmetric $\rho(n,m)\in[0,2]$. In
$\Dcal^\rho(V;v)$ we likewise replace $V(N-ap)$ in~\eqref{sw:norm} by
$\rho(ap,N-ap)V(N-ap)$, keeping $v\SG(N)$ fixed.
For each $1/2<b<1$, Theorems~\ref{obstruct} and~\ref{th:joint} construct a single
$\rho$ vanishing on every prime pair. For almost all even $N$ it preserves
\eqref{sw:pointwise} at the same rate and the divisor comparisons~\eqref{test}
for prescribed partners. Yet $\Dcal^\rho(\Lambda;1)$ and $\Dcal^\rho(E;1)$
are each at least $(1-o(1))M$ in density.
\subsection{Relation to Earlier Work}
Our $F_D$ is the truncated von Mangoldt function of Goldston and
Y{\i}ld{\i}r{\i}m~\cite[(1.1)]{GY}, here with a separate cutoff for each summand of $N$.
In~\eqref{eq:TK} the cofactor $k$ fixes $p\equiv N\bmod k$ and the twist is
$\mu((N-p)/k)$. Huang and Li's $EH_\mu$ hypothesis~\cite[preprint, p.~4]{HLi}
uses $\Lambda(n)\mu(N-n)$ and maximizes over reduced residue classes. We do not assume it.

Paper~I~\cite{W} studies prime complements. Related signed weights and a composite
correlation appear in~\cite{Desk}. To handle two composite arguments we correlate two
nonnegative divisor majorants using Duke, Friedlander and Iwaniec~\cite{DFI}.
Weighted Plancherel estimates give~\eqref{absbasic} and~\eqref{trunc}.
Proposition~\ref{prop:sharp} uses Aquila's translated-support method~\cite[Section~1]{Aquila}
through Paper~I.

Sections~\ref{sw:BV}--\ref{sec:shapes} prove~\eqref{sw:pointwise}, evaluate the
factor integrals and derive two sufficient inequalities. Section~\ref{sh:sec}
uses the local minor-arc estimate of Matom\"aki, Radziwi\l\l\ and Tao~\cite{shMRT}.
Their Theorem~1.3(iv) implies~\eqref{sh:full}. Our cofactor estimate allows a
separate cutoff and prime interval for every target. Sections~\ref{sw:ae}--\ref{sec:typical}
prove~\eqref{est:diff}--\eqref{sw:almostrow}, a stronger dyadic transfer and the
limiting sign masses. The changes of measure in Sections~\ref{sw:model}--\ref{sec:model}
are related to Aquila's prime-free arrays~\cite[Theorem~B]{Aq}. They test the
sufficiency of the estimates. Appendix~\ref{bal:section} treats factorizations with
both factors at least $N^{1/3}$, including the unweighted interval.
\section{Absolute Moments and Divisor Correlations}\label{sec:crt}
Put $B(j)=2|F(j)|+\Lambda(j)$, $B_r(j)=r^{\omega(j)}B(j)$ and $H_N=N/\ph(N)$. By~\eqref{eq:mainterm},
$\SG(N)\asymp H_N$. Write $s_N(U)=\sum_{(j,N)=1}w(j/N)U(j)$ and, for positive $Y(j)$, put
\[
 Q_{u,Y}(j)=F_{Y(j)}(j)-2F_{Y(j)e^{-u}}(j)+F_{Y(j)e^{-2u}}(j).
\]
Write $Q_u$ if $Y(j)=\sqrt j$.

\begin{theorem}[Absolute moments]\label{main}
For $1\le r<3/(2\sqrt2)$, uniformly for $0<\eta\le1$,
\begin{align}
 C(B_r,B_r)&\ll_{r,w}M,\label{mass}\\
 \sum_{\substack{n+m=N,\ (n,N)=1\\P^-(nm)\le N^\eta}}
 w(n/N)B_r(n)B_r(m)&\ll_{r,w}M\eta^{a(r)},\label{small}\\
 s_N(B_r\one_{P^-\le N^\eta})&\ll_{r,w} N\eta^{a(r)}.\label{single}
\end{align}
If $|\log Y(j)-L/2|\le2$ on $N/3<j<2N/3$ and $1\le u\le10^{-3}L$, then
\begin{equation}\label{triangle}
 C(|Q_{u,Y}|,B)+C(B,|Q_{u,Y}|)\ll_w M(u/L)^{\al}.
\end{equation}
\end{theorem}

All four bounds use the following estimate. For coefficients $u_d,v_f$ supported on
$d,f\le N^{0.501}$ put $U(n)=\sum_{d\mid n}u_d$, $V(m)=\sum_{f\mid m}v_f$.
The level is the largest permitted divisor. Write $[u,v]$ and $(u,v)$ for the least common
multiple and greatest common divisor, respectively, and $C_W$ for~\eqref{eq:C} with weight $W$.

\begin{lemma}[A correlation of divisor polynomials]\label{lem:crt}
Suppose the coefficients are bounded by $N^{o(1)}$. For smooth $W$ supported in a fixed compact
subinterval of $(0,1)$ and with each fixed derivative bounded by a fixed power of $L$, we have
\begin{equation}\label{crteq}
 C_W(U,V)=\ph(N)\int_{\mathbb R}W(x)\dd x
 \sum_{\substack{(df,N)=1\\(d,f)=1}}\frac{u_d v_f}{df}
 +O(N^{1-0.0003}).
\end{equation}
The error is uniform over families with uniform coefficient and derivative bounds.
\end{lemma}

\begin{proof}
For $u\mid n$, $v\mid m$, impose the necessary conditions $(uv,N)=(u,v)=1$ before expanding
$\one_{(n,N)=1}=\sum_{d\mid (n,N)}\mu(d)$. Since $d\mid N$, the divisor bound gives cost
$N^{1-0.0005+o(1)}$ for $d>N^{0.0005}$. Otherwise $n=duj$ with $j\equiv(N/d)\bar u\bmod v$.
With $e(t)=\exp(2\pi i t)$ and $\widehat W(y)=\int W(x)e(-xy)\dd x$, Poisson summation gives
\[
 \frac N{duv}\sum_{h\in\mathbb Z}
 \widehat W\left(\frac{hN}{duv}\right)e\left(\frac{h(N/d)\bar u}v\right).
\]
Extending the zero mode to all $d\mid N$ costs $O(N^{1-0.0005+o(1)})$ by the bounds
$\sum_{d,f}|u_d v_f|/(df)=N^{o(1)}$ and
$\sum_{d\mid N,\ d>N^{0.0005}}1/d\le\tau(N)N^{-0.0005}$.
Then $\sum_{d\mid N}\mu(d)/d=\ph(N)/N$ gives the main term in~\eqref{crteq}.

For integers $T>1$, integrating by parts $T$ times with $duv/N\le N^{0.0025}$ gives
\[
 \frac{N}{duv}\sum_{|h|>N^{0.005}}
 \left|\widehat W\left(\frac{hN}{duv}\right)\right|
 \ll_T L^{O_T(1)}N^{-0.0025(T-1)} .
\]
This is negligible for large $T$. The remaining nonzero modes have amplitude $G(t)/|h|$,
where $t=|h|N/(duv)$ and $G(t)=t\widehat W(\pm t)$. Mellin inversion on the imaginary
axis separates the moduli. Integration by parts in the Fourier integral bounds
$(t\partial_t)^j G(t)$ by $O(L^{O(1)}\min(t,t^{-2}))$ for $0\le j\le2$.
Integrating twice by parts in $\log t$ gives
\[
 \left|\int_0^\infty G(t)t^{i\lambda}\frac{\dd t}{t}\right|
 \ll L^{O(1)}(1+\lambda^2)^{-1}.
\]
Since $u^{i\lambda},v^{i\lambda}$ have modulus one, the integrated cost is $L^{O(1)}/|h|$.

For dyadic $u\asymp U_0$, $v\asymp V_0$ apply Duke--Friedlander--Iwaniec~\cite[Theorem~2, (1.5), p.~24]{DFI} with
numerator $|h|N/d$, conjugating for $h<0$. Removing $1/|h|$ gives the bilinear bound
\[
 \ll_\eps (U_0V_0)^{1/2} N^{o(1)}
 (|h|N/d+U_0V_0)^{3/8}(U_0+V_0)^{11/48+\eps}.
\]
The coefficient bounds control the norms even with separate restrictions at primes of $N$.
Treat a singleton modulus $1$ trivially. Before $\eps$ and $o(1)$ the exponent is at most
$0.501+3(1.005)/8+11(0.501)/48=0.9926875$. The $d$-sum, dyadic blocks and harmonic $h$-sum
cost $N^{o(1)}$.
\end{proof}

A squarefree divisor polynomial of level $D$ has $u_d=0$ unless $d\le D$ is squarefree.
Evaluate it on a prime set by including $u_d$ precisely when all primes of $d$ belong to the set. Independently assign each
$p\le N$, $p\nmid N$, to the left set, the right set or neither with probabilities
$1/p,1/p,1-2/p$, respectively. Omit primes dividing $N$. Under this law the coefficient
sum in~\eqref{crteq} equals $\EE_*[UV]$ for two such polynomials, since disjoint prime
lists with products $d,f$ coprime to $N$ occur with probability $1/(df)$.

\paragraph{A product bound for nonnegative polynomials.}
Let $\EE_1$ use independent prime indicators of probabilities $g(p)=1/(p-1)$ for $p\nmid N$, zero
otherwise. For $U,V$ nonnegative on all sets of primes,
\begin{equation}\label{prod}
 \EE_*[UV]\ll\EE_1[U]\,\EE_1[V].
\end{equation}
For $p\nmid N$, the local probability ratio to two independent copies of $\EE_1$ is zero
for simultaneous inclusion and $(p-1)^2/(p(p-2))$ otherwise. Since $2\mid N$, the latter
ratios have bounded product, giving the bound by pointwise nonnegativity.

\paragraph{A sieve polynomial.}
Let $\mathcal P$ consist of primes $\le y$ with $g(p)=1/(p-1)$ off $N$ or $g(p)=1/p$,
omitting zero probabilities. There is a square
\[
 W_{\mathcal P}=\left(\sum_{\substack{d\mid j\\d\le y^4,\ p\mid d\Rightarrow p\in\mathcal P}}
 \lambda_d\right)^2,\qquad \lambda_1=1,\quad
 \mu^2(d)\ge|\lambda_d|,\qquad
 \EE_g W_{\mathcal P}\ll\prod_{\mathcal P}(1-g(p)).
\]
It equals one if $j$ avoids $\mathcal P$. Extend $f(p)=g(p)/(1-g(p))$ and $g$ multiplicatively
on squarefree products. Since $\sum_{l\mid(d,e)}1/f(l)=1/g((d,e))$, the mean diagonalizes
as $\sum_l y_l^2/f(l)$ for $y_l=\sum_{l\mid d}\lambda_d g(d)$. On permitted squarefree
$l\le y^4$ take $y_l=\mu(l)f(l)/G$, $G=\sum_{l\le y^4}f(l)$. Inversion gives
\[
 \lambda_d=\frac{\mu(d) f(d)}{g(d)G}
       \sum_{\substack{k\le y^4/d\\(k,d)=1}} f(k)
\]
with the same restrictions. Since $f(d)/g(d)=\sum_{a\mid d}f(a)$, each product $ak$
occurs once in $G$. Thus $\lambda_1=1$, $|\lambda_d|\le1$ and the mean is $1/G$.
The selected product is $\le y^4$ with probability $G/\prod_{\mathcal P}(1+f(p))$.
Its untruncated logarithm has expectation $\le\log y+O(1)$ by Mertens' theorem,
so Markov's inequality proves the claim for large $y$.

\subsection{A Divisor Majorant for Each Argument}\label{sec:major}
On either side denote the argument by $j$, so $N/3<j<2N/3$ on the support. Put
\[
 \kappa=10^{-4},\quad s_i=10^6\,2^i,\quad Z_i=L/s_i,\quad
 z_i=e^{Z_i},\quad y_i=e^{Z_i/2}=z_{i+1}.
\]
Stop at the first $J$ with $s_J\ge10^8\log L$. Throughout the proof of Theorem~\ref{main},
$Q_{h_0}$ denotes the second difference of step $h_0$ with any cutoff $Y$ in~\eqref{triangle}.
Discard $j$ with $\prod_{p\mid j,\,p\le z_J}p>N^\kappa$. Their count is at most
\[
 N e^{-\kappa s_J}\prod_{p\le z_J}(1+p^{-1+1/Z_J})
 \ll N L^{-9999}
\]
by Rankin's inequality and $\sum_{p\le e^Z}(p^{1/Z}-1)/p\ll1$. Since $B_r,|Q_{h_0}|\ll L\tau(j)^2$,
two applications of Cauchy--Schwarz bound the contribution of $D$ indices by
\[
 \ll L^2D^{1/2}\left(\sum_{n<N}\tau(n)^8\right)^{1/4}
             \left(\sum_{n<N}\tau(N-n)^8\right)^{1/4}.
\]
At prime powers $\tau^8\le\tau_{256}$ for the ordered divisor functions $\tau_k$.
Thus $\sum_{j\le N}\tau(j)^8\ll NL^{255}$ and discarded pairs cost $O(NL^{-2000})$.

If $\prod_{p\mid j,\,p\le y_0}p\le N^\kappa$, take this product as $a$ at scale $i=0$.
Otherwise multiply distinct primes of $j$ in increasing order until the product $a$ first
exceeds $N^\kappa$. Its last prime lies in $(y_i,z_i]$ for some $1\le i<J$.
With $z=z_i,\ y=y_i,\ Z=Z_i,\ s=s_i$ we have
\begin{equation}\label{select}
 \rad(j)=ab,\quad a\le N^{0.000101},\quad
 p\mid a\Rightarrow p\le z,\quad p\mid b\Rightarrow p>y,\quad
 (a,b)=1,\qquad \omega(b)\le2s .
\end{equation}
For $i>0$ require $a>N^\kappa$. Since $\mu$ vanishes on nonsquarefree divisors, radicals
suffice even for nonsquarefree $j$. With $G_a(x)=\sum_{d\mid a}\mu(d)(x-\log d)_+$,
\[
 F(j)=\sum_{u\mid b}\mu(u)G_a(\tfrac12\log j-\log u).
\]
For $\omega(a)\ge2$, affine cancellation confines $G_a$ to $[0,\log a]$ and $\Lambda(j)=0$.
Only $i=0$ allows $a=p$ or $a=1$. Both $|G_a|$ and $\Lambda(j)$ are bounded by $\log p$
in the former case and by $L$ on the relevant range in the latter.

\paragraph{Positive coefficients before sieving.}
For $\omega(a)\ge2$ put $M_a(u)=\sup_{|v|\le2}|G_a(L/2-\log u+v)|$.
For $|Q_{h_0}|$ replace $G_a$ here by
$G_a^{[h_0]}(x)=G_a(x)-2G_a(x-h_0)+G_a(x-2h_0)$.
Either way $M_a(u)$ vanishes unless $N^{0.49}<u\le e^2\sqrt N$.
For each eligible $a$ take the sieve square $W_a$ for $p\le y$, $p\nmid aN$,
with probabilities from $\EE_1$. Define
\[
 U_i(j)=10(2r)^{2s}\!
 \sum_{\substack{a\mid j\\a\ {\rm eligible}}} r^{\omega(a)} W_a(j)
 \begin{cases}
 L,&a=1,\\
 \log p,&a=p,\\
 \displaystyle\sum_{\substack{u\mid j,\ \mu^2(u)=1\\P^-(u)>y,\ (u,a)=1}}
 M_a(u),&\omega(a)\ge2 .
 \end{cases}
\]
Eligibility is independent of $j$. Require $a$ squarefree, $(a,N)=1$, $a\le N^{0.000101}$,
$p\mid a\Rightarrow p\le z$ and, for $i>0$, $a>N^\kappa$. The conditions on $b$
in~\eqref{select} apply only to the selected factorization. For $Q_{h_0}$ take $r=1$ and replace $L,\log p$ by
$h_0,\min(h_0,\log p)$, respectively, since the second difference of $x_+$ is a
$1$-Lipschitz triangle of height $h_0$. The factor $10$ covers these bounds.

For $P^-(j)\le N^\eta$ require $P^-(a)\le N^\eta$ if $N^\eta\le y$,
retaining all $a$ otherwise. On surviving reduced pairs the selected $a$ in~\eqref{select}
has $W_a=1$, so summing over $i$ majorizes each required absolute weight. Each term is a
nonnegative multiple of a square on every prime set. The levels are at most
$N^{0.000101}\cdot e^2\sqrt N\cdot y^8<N^{0.501}$. Coefficients are $N^{o(1)}$ since
$s=O(\log L)$, $M_a(u)\ll L\tau(a)$ and each constituent divisor divides the final
modulus, bounding multiplicity by a fixed power of its divisor function.

\paragraph{Expectation of the sieve square.}
Write $b_0(a)=\prod_{p\mid a,p>2}p/(p-2)$ and interpret divisibility as prime set inclusion.
Independence, the sieve square and Mertens' theorem with
$\prod_{p\mid N,p>2}(p-1)/(p-2)\ll H_N$ give
$\EE_1[\one_{a\mid j}W_a]\ll (H_N/Z)b_0(a)/a$.
Requiring all primes of $u$ costs an extra factor $O(1/u)$ since $u$ is rough,
$(u,a)=1$ and $\omega(u)\le 2s+1$ in its range.

\subsection{Fourier Bounds for the Small Factors}\label{sec:fourier}
For either $G=G_a$ or $G_a^{[h_0]}$, $\omega(a)\ge2$, we have
\begin{equation}\label{mesh}
 \sum_{P^-(u)>y}\frac{M_a(u)}u
 \ll Z^{-1}\big(\|G\|_1+\|G'\|_1\big).
\end{equation}
Partition $L/2-\log u$ into unit intervals. On each relevant interval the sieve square
with probabilities $1/p$ gives reciprocal sum $O(1/Z)$ over rough $u$. The rounding error
$O(y^8)$ before reciprocal weighting is harmless since $u>N^{0.49}$. Enlarge each interval
by two on both sides. These intervals have bounded overlap, and on each,
$\sup|G|$ is bounded by the mean of $|G|$ plus the integral of $|G'|$.

Fix $C_0=10^5$ and set
\[
 D(a)=\frac{r^{\omega(a)}b_0(a)a^{C_0/Z}}{a},\qquad
 \gamma=\sqrt2\,r,\qquad \alpha=3/2-\gamma>0 .
\]
Define $D$ on all squarefree integers, with $b_0(2)=1$. Sum over squarefree
$a\le N^{0.000101}$ with $\omega(a)\ge2$ and $p\mid a\Rightarrow p\le e^Z$.
For either family, writing $G$ for its member at $a$, set
$\mathcal L(G)=\sum_a D(a)(\|G\|_1+\|G'\|_1)$. We need
\begin{align}
 \mathcal L(G)&\ll_r L^{1/2}Z^{3/2}, \label{norm}\\
 \mathcal L(G\,;\,P^-(a)\le e^b)&\ll_r
 L^{1/2}Z^{3/2}(b/Z)^\alpha\quad(\log 2\le b\le Z),\label{mark}\\
 \mathcal L(G^{[h_0]})&\ll_r L^{1/2}Z^{3/2}\min(1,(h_0/Z)^\alpha).\label{diff}
\end{align}

\paragraph{Frequency decomposition.}
Use $\widehat G(t)=\int_{\R}G(x)e^{-itx}\dd x$. Taking two distributional derivatives gives
$\widehat G_a(t)=-t^{-2}\prod_{p\mid a}(1-p^{-it})$ for $t\ne0$.
The derivative and second difference introduce factors $it$ and $(1-e^{-ith_0})^2$,
respectively. Since all supports have length $O(L)$, Cauchy--Schwarz and Plancherel
bound each norm by $O(\sqrt L)$ times the sum of Fourier $L^2$ norms over bands.

On each band extend $Y_p>0$ multiplicatively to $Y(a)$. For a common multiplier $m(t)$,
Cauchy--Schwarz bounds the weighted sum of band norms by
\[
 \left(\sum_a\frac{D(a)}{Y(a)}\right)^{1/2}
 \left(\int_{\rm band}|m(t)|^2
 \sum_a D(a)Y(a)\prod_{p\mid a}|1-p^{-it}|^2\dd t\right)^{1/2}.
\]
Denote the sums over $a$ by $P_0,Q_0(t)$. Having used the support bound, we may now
drop $a\le N^{0.000101}$ for upper bounds. For $p\le e^Z$, uniformly in $Z$,
\[
 D(p)\ll_{C_0}1/p,\qquad \sum_{p\le e^Z}|D(p)-r/p|\ll_{r,C_0}1,
\]
by $p^{C_0/Z}-1\ll_{C_0}(\log p)/Z$. Constants below may absorb $C_0$.

\paragraph{Middle bands.}
For $1/(2T)<|t|\le1/T$, $1\le T\le Z$, put $Y_p=T/\log p$ below $e^T$ and $1/\sqrt2$ above. Then
\begin{equation}\label{eul}
 P_0,\ Q_0(t)\ll_r (Z/T)^\gamma.
\end{equation}
Below $e^T$ the Euler-product logarithms are bounded by $O(\sum_{p\le e^T}\log p/(Tp))=O(1)$. Above
$e^T$ the first logarithm is at most $\gamma\log(Z/T)+O(1)$. For the second use
$|1-p^{-it}|^2=2-2\cos(t\log p)$ and
\[
 \sum_{e^T<p\le e^Z}\frac{\cos(t\log p)}p
 =\int_T^Z\cos(tv)\frac{\dd v}v+O(1)=O(1).
\]
Partial summation with the classical prime number theorem gives the first equality
uniformly for $|t|\le1$, integration by parts the second. Requiring a prime $\le e^b$
with $b\le T$ gains $O(b/T)$ in each sum in~\eqref{eul} by summing the designated
prime's local factor.

\paragraph{Extreme bands.}
For $|t|\le1/Z$ take $Y_p=Z/\log p$. Then $P_0\ll1$ and $Q_0(t)\ll(tZ)^4$,
since nonconstant Euler terms sum to $O((tZ)^2)$ and two primes are required.
Designating a prime $\le e^b$ gains $O(b/Z)$ in both sums, since in $Q_0$ it contributes
$O((tZ)^2 b/Z)$ and another prime is necessary.

For $|t|>1$ take $Y_p=1/\sqrt2$. Then $P_0\ll Z^\gamma$ and
$Q_0(t)\ll Z^\gamma(1+\log(2+|t|))^{O_r(1)}$.
Above $\log p=C(1+\log(2+|t|))^3$, partial summation with prime number theorem error
$O(x\exp(-c\sqrt{\log x}))$ bounds the cosine sum by $O(1)$. Below this threshold
use Mertens' reciprocal sum bound. The derivative integral converges since its squared
multiplier is $O(t^{-2})$.

\paragraph{Summation.}
Before multiplication by $\sqrt L$, the low band costs $O(Z^{3/2})$ for $G$ and $O(Z^{1/2})$ for $G'$,
the high band $O(Z^\gamma)$ for either. Dyadic middle bands $T=1,2,4,\dots$, truncated
at the low band, cost $\ll_r Z^\gamma T^\alpha$ each for $G$, with an extra $1/T$
for $G'$. This proves~\eqref{norm}. Marking gains $\min(1,b/T)$ on middle bands and
$b/Z$ on the low band. Differences gain $O(\min(1,(h_0/T)^2))$ and
$O(\min(1,(h_0/Z)^2))$, respectively. Since $0<\alpha<1$ and $b\ge\log2,\ h_0\ge1$,
geometric summation proves~\eqref{mark} and~\eqref{diff}, including the high band.
This is the Plancherel method of~\cite[Sections~4 and~5]{W} with factor $r$ in the prime sums.

\subsection{Completion of the Absolute Bounds}\label{sec:finish}
For $i>0$, $a>N^\kappa$ permits inserting $a^{C_0/Z}\exp(-C_0\kappa s)\ge1$
in the expectation bound. At $i=0$ include the fixed factor $\exp(C_0\kappa s_0)$.
By~\eqref{mesh} and~\eqref{norm} the contribution to $\EE_1 U_i$ from $\omega(a)\ge2$ is
\[
 \ll_r H_N(2r)^{2s}e^{-10s}Z^{-2} L^{1/2}Z^{3/2}
 \ll_r H_N e^{-7s}\sqrt s .
\]
Requiring a prime $\le N^\eta$ gains $O((\eta s)^\alpha)$ by~\eqref{mark} for
$\eta L\le Z/2$. Otherwise the same bound holds since $\eta s>1/2$. The sum is empty for $N^\eta<2$.
For $Q_{h_0}$ the gain is $O((h_0s/L)^\alpha)$ by~\eqref{diff}.

The cases $a=1,p$ occur only at $i=0$ and contribute
$\ll_r H_N Z^{-1}(L+\sum_{p\le z}(\log p)/p)\ll_r H_N$.
For $\eta L\le Z/2$, marking excludes $a=1$ and truncates the sum at $e^{\eta L}$,
giving $O_r(H_N\eta^\alpha)$ since $s_0$ is fixed. Otherwise use $1\ll(\eta s_0)^\alpha$.
For the second difference,
\[
 h_0+\sum_{p\le z}\frac{\min(h_0,\log p)}p
 \ll h_0(1+\log_+(Z/h_0)),
\]
giving $O(H_N(h_0/L)^{a(1)})$ for fixed $s_0$.

Summing over scales gives expectations $O_r(H_N)$, $O_r(H_N\eta^{a(r)})$ and
$O(H_N(h_0/L)^{a(1)})$, respectively. Apply Lemma~\ref{lem:crt} and~\eqref{prod}
to the majorants, marking one argument at a time. For~\eqref{single} take $V=1$
and use $\ph(N)H_N=N$. The same divisor moment bound controls the discarded indices in this estimate as well.
The two marked events cover~\eqref{small}. Since $\ph(N)H_N^2\asymp N\SG(N)$ and
the errors are absorbed even at $\eta L=\log 2$ and $h_0=1$, Theorem~\ref{main} follows.

\section{Recovering the Signed Sum}\label{sec:signed}

\subsection{Two Divisor Means}
Fix $0<c<1/2$. Uniformly for $N^c\le Y\le N^{1-c}$, $Q\le N^2$ and each fixed $A>0$, we have
\begin{align}
 \sum_{(d,Q)=1}\frac{\mu(d)}d\log_+(Y/d)
 &=Q/\ph(Q)+O_{A,c}(L^{-A}),\label{pnt1}\\
 \sum_{(d,N)=1}\frac{\mu(d)}{\ph(d)}\log_+(Y/d)
 &=\SG(N)+O_{A,c}(L^{-A}).\label{pnt2}
\end{align}

The coefficient series with factor $d^{-s}$ equal $H(s)/\zeta(1+s)$. At primes excluded by coprimality
$H$ has factor $(1-p^{-1-s})^{-1}$, elsewhere one in~\eqref{pnt1} and
$(1-p^{-s}/(p-1))/(1-p^{-1-s})$ in~\eqref{pnt2}. For $H(s)=\sum h(k)k^{-s}$,
$\rho=1/\log L$, we have $\sum|h(k)|k^\rho\ll(\log L)^{O(1)}$. Indeed the absolute
local factors are $1+O(p^{-2+\rho})$ away from excluded primes. For excluded primes
use $p^\rho\le e$ through $L$. Above $L$ there are at most $2L/\log L$ such primes,
each with $p^{-1+\rho}\le e/L$.
Convolve with $\mu(d)/d$. The moment controls $k>\sqrt Y$ with negligible error.
For $k\le\sqrt Y$ the classical prime number theorem gives
$\sum_{d\le t}\mu(d)\log(t/d)/d=1+O_{A,c}((\log t)^{-A})$ at $t=Y/k$.
Evaluating $H(0)$ proves both formulas. Replacing $\log_+(Y/d)$ by $\one_{d\le Y}$
gives $O_{A,c}(L^{-A})$ in both by $\sum_{d\le t}\mu(d)/d\ll_A(\log t)^{-A}$.
The second formula also holds with any even modulus $\le N^2$ replacing $N$ in the
coprimality condition and singular series.

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
Since $|E|\le B$, \eqref{absbasic} follows from~\eqref{mass} with $r=1$.
For $\omega(nm)>k$ use $|E(n)E(m)|\le r^{-k}B_r(n)B_r(m)$ and~\eqref{mass}.
For $P^-(nm)\le N^\eta$ use~\eqref{small} with $r=1$. Together these give~\eqref{trunc}.

To evaluate $C(E,E)$ first omit squarefreeness. In $C(F,F)$ freeze both cutoffs on a
smooth partition of unity in $n/N$ of mesh $L^{-A-20}$ using normalized translates of a
fixed bump with bounded overlap. Lipschitz continuity of the positive part gives error
$O_w(L^{-A-20}\tau(j))$ per weight, hence $O_{w,A}(NL^{-A})$ overall by the second
divisor moment. On each cell with frozen cutoffs $Y,Y'$, Lemma~\ref{lem:crt} gives
the main term density before integration in $n/N$
\[
 \frac{\ph(N)}N
 \sum_{(d,N)=1}\frac{\mu(d)}d\log_+(Y/d)
 \sum_{(e,Nd)=1}\frac{\mu(e)}e\log_+(Y'/e).
\]
Applying~\eqref{pnt1} to the inner sum converts $1/d$ to $1/\ph(d)$ after the prefactor.
Then~\eqref{pnt2} gives $\SG(N)$ to arbitrary logarithmic precision. The outer absolute sum
costs $O(L^2)$ and summing the cell errors preserves a power saving.
Hence $C(F,F)=M+O_{w,A}(NL^{-A})$.

For $C(\Lambda,F)$ and $C(F,\Lambda)$ take $h_0=B_0\log L$ with $B_0$ sufficiently large.
Replace $F(j)$ by $2F_{\sqrt j\,e^{-h_0}}(j)-F_{\sqrt j\,e^{-2h_0}}(j)$
at cost $O_w(M(h_0/L)^{a(1)})$ by~\eqref{triangle}.
Both sums have moduli $d\le\sqrt N/L^{B_0}$. For $(d,N)=1$ the other variable lies in
$N\bmod d$. The weighted coefficient has norm plus variation $O_w(L)$.
Maximal Bombieri--Vinogradov~\cite[Theorem~3.4, p.~35]{Ford} and partial summation replace the
von Mangoldt sum by integration against density $1/\ph(d)$ at cost $O_w(NL^{-3})$
per cutoff. Increasing $B_0$ absorbs the extra $L$ from the prime logarithm in partial
summation. A prime in either support cannot divide $N$ since $N/3<p<2N/3$ and $N/2$ lies outside both supports. Proper powers cost
$O_w(N^{1/2+o(1)})$ since reversing the sums leaves at most $\tau(N-p^\nu)$ moduli
per $p^\nu$. Formula~\eqref{pnt2} gives $M$ for each cutoff in either orientation.

Finally $C(\Lambda,\Lambda)=R_w+O_w(N^{1/2}L^3)$ by counting proper powers. Thus for $E^{\mathrm{raw}}=2F-\Lambda$,
\[
 C(E^{\mathrm{raw}},E^{\mathrm{raw}})=4M-2M-2M+R_w+O_w(M(\log L/L)^{a(1)}).
\]
A repeated prime $p\le L^{1000}$ in either variable costs $O_w(M(\log L/L)^{a(1)})$ by~\eqref{small}.
For $p>L^{1000}$ the count of affected integers is $\ll N/L^{1000}$ by summing $N/p^2$.
Cauchy--Schwarz with $B(j)\ll L\tau(j)$ and the fourth divisor moment gives $O_w(NL^{-400})$. This
justifies inserting both squarefree restrictions in absolute value and proves \eqref{signeq}.
\end{proof}

\paragraph{The cofactor formula.}
Independently, for~\eqref{eq:prior} apply~\eqref{eq:YK} with $K=\sqrt N$.
Since $Y(j)=j/\sqrt N$ satisfies~\eqref{triangle}, replacing $F_{Y(j)}$ by
$2F_{Y(j)e^{-h_0}}-F_{Y(j)e^{-2h_0}}$ costs $O_w(M(\ell/L)^{\al})$ against the prime logarithm.
Both shortened weights have variation $O_w(L)$ per divisor. The progression argument
therefore gives $M$ within this error, while $\Lambda$ gives $R_w$ up to proper powers,
proving~\eqref{eq:prior}.

\subsection{A Refinement Using Central Weights}
Put
\[
 \Phi(x)=\frac{x^{\delta_F}}{(1+\log(1/x))^{3/2}}\quad(0<x\le1),
 \qquad \delta_F=1-\frac{1+\log\log 2}{\log 2}.
\]
The following refinement uses the central weights of Paper~I~\cite{W}.

\begin{proposition}\label{prop:sharp}
For all sufficiently large even $N$,
\[
 C(E,E)=R_w+O_w\big(M\Phi(\ell/L)\big).
\]
Consequently, uniformly for $0\le u\le L/100$,
\begin{equation}\label{eq:strongbridge}
 T_{\sqrt N e^{-u}}(N)=M-C(E,E)+O_w\big(M\Phi((u+\ell)/L)\big).
\end{equation}
\end{proposition}
Paper~I, Theorem~1.4, treats $w$ on the lower half. We extend it to primes in the second argument.

\begin{lemma}[Central weights in both orientations]\label{lem:both}
For $\psi=w$ or $w^\vee$ put
\[
 S_\psi(g)=\sum_p\psi(p/N)\log p
 \left|\sum_{d\mid N-p}\mu(d)g(\log d-L/2)\right|.
\]
Uniformly over intervals $I\subset[-L/20,L/20]$ with either endpoint convention, and
over $g_{c,T}(x)=(T-|x-c|)_+$ with $T\ge1$ and $|c|+T\le L/20$, we have
\[
 S_\psi(\one_I)\ll_w M\Phi(1/L),\qquad
 S_\psi(g_{c,T})\ll_w M\Phi(T/L).
\]
\end{lemma}
\begin{proof}
For $w$ apply~\cite[Theorem~1.4]{W} with $\Var(\one_I)\le2$.
For $w^\vee$ we verify the reduction in~\cite[Sections~4.1--4.3 and~6.1]{W} at scales
$Z_j=2^{-j}L/500$, $s_j=L/Z_j$, $z=e^{Z_j}$. The discarded sets and choice of scale use
only $m=N-p<N$ and $\log p\le L$. For each remaining integer at scale $j$ we have $m=ab$,
$(a,b)=1$, $a\le N^{1/10}$ and $b$ free of prime factors below $\sqrt z$.
Write $G_a(x)=\sum_{d\mid a}\mu(d)g(\log d-x)$. Expanding over $u\mid b$ bounds
the inner absolute value by $\sum_{u\mid b}|G_a(L/2-\log u)|$. The support forces
$N^{0.35}\le u\le N^{0.55}$, so $V=N/(au)\ge N^{0.35}$.

Write $b=uv$. Now $N/2<N-auv<2N/3$ places $v$ in $(V/3,V/2)$ of length $V/6$.
Since $\sqrt z\le N^{1/1000}\le(V/6)^{1/4}$ and $p>\sqrt z$, sieve $v(N-auv)$
by the primes $r<\sqrt z$. As $r\nmid u$, there are two forbidden classes if
$r\nmid aN$, one if $r$ divides exactly one of $a,N$, and all classes if
$r\mid(a,N)$. Thus by~\cite[Lemmas~2.2 and~2.4(a)]{W},
\[
 \#\{v\text{ admissible}\}\ll V\SG(N) Z_j^{-2}\mathcal B(a),\qquad
 \mathcal B(a)=\prod_{\substack{r\mid a\\r>2}}\frac{r-1}{r-2}.
\]
This recovers the bound in~\cite[Section~4.3]{W} before summing over $u$.
The mesh estimate involves only $u,G_a$. Thus with the same sets $\mathcal A_j$
and seminorms $\mathcal I_j(g)=\sum_{a\in\mathcal A_j}\mathcal B(a)\|G_a\|_1/a$,
the reduction~\cite[Section~6.1, (5)]{W} gives
\[
 \frac{S_{w^\vee}(g)}M\ll_w
 \sum_{j=0}^{J-1}\frac{L}{Z_j^3}\mathcal I_j(g)
 +L^{-5}(\sup|g|+\Var(g)),
\]
where $J$ is the first index with $Z_J\le L/(10^4\ell)$. The translation-invariant
bounds in~\cite[Section~6.4]{W} give $\mathcal I_j(g)\ll e^{-s_j/20}L^2\Phi(T/L)$,
taking $T=1$ for indicators. Since $\sum_j s_j^3 e^{-s_j/20}\ll1$ and the last
term is $O(L^{-4})$, both assertions follow.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Put $\widetilde F(j)=\mu^2(j)F(j)$. For squarefree $b\le L^C$, $(b,P)=1$,
and $f(d)=d$ or $\ph(d)$, writing $c=(b,d)$ and $v=d/c$ gives
\[
 \sum_{(d,P)=1}\frac{\mu(d)\mathcal L(Y/d)}{f([b^2,d])}
 =\frac{1}{f(b^2)}\sum_{c\mid b}\mu(c)
   \sum_{(v,Pb)=1}\frac{\mu(v)}{f(v)}\mathcal L(Y/(cv)).
\]
Here $\mathcal L(t)=\log_+t$ or $\one_{t\ge1}$, $N^{0.45}\le Y\le N^{0.55}$ and
$P\le N^{1.6}$. By the convolution in~\eqref{pnt1}--\eqref{pnt2}, excluding precisely
the primes of $Pb$ and taking $N\mid P$ for $f=\ph$, the inner sum is constant in $c$
up to $O_{A,C}(L^{-A})$ for every fixed $A$. For indicators it is $O_{A,C}(L^{-A})$
by the prime number theorem for $\sum_{d\le x}\mu(d)/d$. Thus for $b>1$,
$\sum_{c\mid b}\mu(c)=0$ gives $O_{A,C}(\tau(b)L^{-A}/f(b^2))$.

In correlations with weights $O(L\tau(j))$ replace $\mu^2(j)$ by
$\sum_{b\le L^C,\ b^2\mid j}\mu(b)$. Only $O(NL^{-C})$ indices have $b^2\mid j$ for
$b>L^C$, and truncation costs at most an extra factor $\tau(j)$ pointwise.
H\"older's inequality with the eighth divisor moment thus gives error $O_A(NL^{-A})$
for $C$ sufficiently large in terms of $A$.

In $C(\widetilde F,\widetilde F)$ freeze cutoffs as for~\eqref{signeq}, using mesh
$L^{-A-40}$ to absorb extra divisor factors. The moduli $l=[b^2,d]<N^{0.501}$ have
coefficients $O(L\tau(l)^2)$. Apply Lemma~\ref{lem:crt} for general coefficients.
To the inner sum of the main term apply the local identity with $f(d)=d$, adjoining the outer
modulus to $N$. Only $b=1$ survives to arbitrary logarithmic precision, since grouping
by $l$ bounds the outer absolute sum by $\ll L\sum_{l\le N^{0.501}}\tau(l)^2/l\ll L^5$.
Together with $\ph(N)/N$ the surviving factor converts the outer denominator to its
totient. Applying the identity again with $f=\ph$, $P=N$ leaves $\SG(N)$.
Thus $C(\widetilde F,\widetilde F)=M+O_{A,w}(NL^{-A})$.

In $C(\Lambda,\widetilde F)$ discard proper prime powers at cost $N^{1/2+o(1)}$.
Take $h_0=B\log L$, $D_0=\sqrt N e^{-h_0}$ and $v(j)=\frac12\log(j/N)\in[-1,0]$
on the support. Under the squarefree restriction replace $F(j)$ by
\[
 2F_{D_0}(j)-F_{\sqrt N e^{-2h_0}}(j)
      +v(j)\sum_{\substack{d\mid j\\d\le D_0}}\mu(d).
\]
Indeed $F_{\sqrt N}-2F_{D_0}+F_{\sqrt N e^{-2h_0}}$ has triangular profile of height $h_0$
centered at $-h_0$. After subtracting the $v(j)$ term the remaining difference is
\[
 \int_0^{v(j)}
  \sum_{\substack{d\mid j\\D_0<d\le\sqrt N e^t}}\mu(d)\dd t .
\]
Take absolute values, drop $\mu^2(j)$ and extend the integral of the absolute value to $[-1,0]$.
Since $(-h_0,t]$ lies in the central range, Lemma~\ref{lem:both} applies uniformly
for each fixed $t$ and to the triangle, giving total error $O_w(M\Phi(h_0/L))$.

Fix the desired logarithmic saving. Choose the squarefree truncation exponent $C$
and the Bombieri--Vinogradov exponent $B_0$ sufficiently large, then take $B>2C+B_0$.
After truncation only $l=[b^2,d]\le\sqrt N/L^{B_0}$ with $(l,N)=1$ occur.
Apart from the prime logarithm, the coefficient at $l$ has supremum norm and total
variation $O_w(L\tau(l)^2)$. For maximal progression errors $\mathcal E_l$ in prime
counts, Cauchy--Schwarz bounds $\sum_l\tau(l)^2\mathcal E_l$ by
\[
 \left(\sum_l\mathcal E_l\right)^{1/2}
 \left(\sum_l\tau(l)^4\mathcal E_l\right)^{1/2}.
\]
The second sum is $O(NL^{32})$ by $\mathcal E_l\ll N\tau(l)/l$ and
$\tau(l)^5\le\tau_{32}(l)$. Thus a saving of $L^{60}$ in the first gives $O(NL^{-14})$
after Cauchy--Schwarz. Partial summation costs $O_w(L^2)$ including the prime logarithm.
Increasing the progression exponent as needed gives the prime average with density $1/\ph(l)$ to
arbitrary logarithmic precision. The local identity then gives $M$ for each logarithmic
cutoff and zero for the unlogged term to this precision. Hence
$C(\Lambda,\widetilde F)=M+O_w(M\Phi(h_0/L))$, likewise after reflection.
Since $E=2\widetilde F-\mu^2\Lambda$ and $\mu^2\Lambda$ differs from $\Lambda$ only on
proper powers, expanding the correlation and using $\Phi(h_0/L)\ll_B\Phi(\ell/L)$
proves the first assertion.

We prove~\eqref{eq:strongbridge} in both orientations, including the reflected form
of~\cite[Corollary~1.3(ii)]{W}. Set $K=\sqrt N e^{-u}$, $D=\sqrt N e^u$ and
$v_1(j)=\log(j/N)$. By~\eqref{eq:YK} we need the prime average of $F_{D e^{v_1(j)}}(j)$
for $j=N-p$. With the same $h_0,D_0$ use
\[
 2F_{D_0}(j)-F_{\sqrt N e^{-u-2h_0}}(j)
       +v_1(j)\sum_{\substack{d\mid j\\d\le D_0}}\mu(d).
\]
Subtracting this expression from $F_{D e^{v_1(j)}}(j)$ gives the triangular divisor
weight of height $u+h_0$ centered at $-h_0$, plus
\[
 \int_0^{v_1(j)}
       \sum_{\substack{d\mid j\\D_0<d\le D e^t}}\mu(d)\dd t .
\]
The logarithmic knots in centered coordinates are $u,-h_0,-u-2h_0$.
For large $N$, $-\log 3<v_1(j)<0$, $D_0<D/3$ and $u+2h_0<L/20$.
Hence $(-h_0,u+t]$ is central for every fixed $t\in[-\log3,0]$. Extending the
integral of the absolute value to this fixed range, Lemma~\ref{lem:both} gives cost $O_w(M\Phi((u+h_0)/L))$.
Maximal Bombieri--Vinogradov as above, \eqref{pnt2} and the unlogged estimate give
combined average $M+O_w(NL^{-3})$ for the shortened terms. The prime average of
$\Lambda(j)$ is $R_w$ up to proper powers. Combining the uniform bound
$\Phi((u+h_0)/L)\ll_B\Phi((u+\ell)/L)$ with the first assertion gives~\eqref{eq:strongbridge}.
\end{proof}

\section{Factor Switching and Bilinear Dispersion}\label{sw:BV}
For convolution estimates see Motohashi~\cite{Mot} and Bombieri, Friedlander and
Iwaniec~\cite[Theorem~0(b)]{BFI}, and for fixed products of distinct primes
see~\cite[Theorem~3.2]{L}. Here factors may be as small as $\exp(L^\delta)$.
Discrete Fourier expansion separates cofactor-dependent prime intervals and
weights before the large sieve~\cite{Vau}.

\begin{lemma}\label{sw:disp}
Let $Z=\exp(L^\delta)$ with $0<\delta<1$ fixed. Suppose
\[
 b(j)=\sum_{\substack{ap=j\\a,p>Z,\ p\ {\rm prime}}} b_a(p),
\]
where the coefficients are supported in $N/4\le ap\le N$. On each dyadic interval of $p$ suppose $b_a$
extends to a function of norm plus total variation at most $L^C\tau(a)^C$, for fixed $C$. For every
$D>0$ some $B=B(C,D,\delta)$ gives
\begin{equation}\label{sw:BVeq}
 \sum_{q\le\sqrt N/L^B}\ \max_{(c,q)=1}\ \sup_y
 \left|\sum_{\substack{j\le y\\j\equiv c\bmod q}} b(j)
 -\frac1{\ph(q)}\sum_{\substack{j\le y\\(j,q)=1}} b(j)\right|\ll N L^{-D}.
\end{equation}
All constants are uniform over the indicated coefficient systems.
\end{lemma}
\begin{proof}
Split into dyadic blocks $a\asymp U$, $p\asymp V$ with $UV\asymp N$ and $U,V\gg Z$.
Orthogonality leaves nonprincipal characters modulo $q=kr$ of conductor $r>1$.
Pass to primitive characters by imposing $(ap,k)=1$ and using $1/\ph(kr)\le1/(\ph(k)\ph(r))$.

For $r\le L^{C_1}$ fix $a$. Since $\log V\gg L^\delta$, Siegel--Walfisz~\cite[Corollary~11.21, (11.37)]{MV}
with modulus exponent chosen in terms of $\delta,C_1$ gives arbitrary log savings in $N$ over $p$.
Apply partial summation with the variation bound. Removing $p\mid k$ costs $O(L)$
primes per $a$, gaining $1/V\ll1/Z$ relative to $UV$. For a total $O(NL^{-D})$,
absorb all fixed log powers, including $O(L^{C_1})$ conductors,
$\sum_{k\le N}1/\ph(k)\ll L$ and the dyadic blocks.

\paragraph{Large conductors and changing endpoints.}
Fix $k$ and $r\asymp R>L^{C_1}/2$. To separate the cutoffs, extend $b_a$ to integers
in the prime block and pad with zeros to a cycle of length $\asymp V$.
Summation by parts bounds its normalized discrete Fourier coefficient at centered
frequency $j$ by $O(L^C\tau(a)^C/(1+|j|))$. Each frequency gives a sequence in $a$
times a modulated prime indicator, imposing $(a,k)=(p,k)=1$ separately.
For the common cutoff $ap\le y$ the maximal bilinear large sieve~\cite[Lemma~3, p.~15]{Vau} gives
\[
 \sum_{r\asymp R}\frac r{\ph(r)}
 \sum_{\chi\bmod r}^{*}\sup_y
 \left|\sum_{ap\le y}\alpha_a\beta_p\chi(ap)\right|
 \ll L^{O(1)}\sqrt{(U+R^2)(V+R^2)}
       \|\alpha\|_2\|\beta\|_2.
\]
The star denotes primitive characters. For the maximum, take half-integers $y\asymp UV$
and truncate Perron inversion on $\Re s=1/L$ at height $N^4$. Since
$|\log(y/(ap))|\gg 1/N$, the indicator error is $O(N^{-3})$. Cauchy--Schwarz over
$a,p$ gives $O(N^{-3}\sqrt{UV}\|\alpha\|_2\|\beta\|_2)$ per character, negligible
after summing character weights. In the integral take absolute values before the
supremum, using $|y^s|\ll1$. Cauchy--Schwarz over primitive characters and the
multiplicative large sieve with twists $a^{-s},p^{-s}$ supply the two square-root
factors, and $\int|\dd s/s|\ll L$ on the segment. Divisor moments bound the norm
product by $\sqrt{UV}L^{O_C(1)}/(1+|j|)$. Summing frequencies and restoring
$1/\ph(r)$ costs
\[
 \ll L^{O_C(1)}\frac{\sqrt{UV(U+R^2)(V+R^2)}}{R}
 \ll L^{O_C(1)}\left(\frac N R+\frac{N}{\sqrt Z}+R\sqrt N\right).
\]
For $R\ll\sqrt N/(kL^B)$ sum over $k$ with weights $1/\ph(k)$, then over dyadic blocks.
This proves \eqref{sw:BVeq} upon choosing $C_1,B$ above $D$ plus the fixed log
losses, then increasing the Siegel--Walfisz saving.
\end{proof}

\subsection{The Switched Sum}

Each squarefree composite $n$ occurs $\omega(n)$ times. Thus for any $V$,
\begin{equation}\label{sw:switch}
 C(E,V)=\sum_{a\ge2}\sum_{\substack{p\ {\rm prime},\ ap<N\\(ap,N)=1}}
    w(ap/N)L_a(p)V(N-ap).
\end{equation}
The sets $\mathcal A=\{a\ge2:\omega(a)=1\ \text{or}\ 3\}$ and $\mathcal H=\{a\ge2:\omega(a)\ge5\}$
isolate $A$ and $H$ on the support of $L_a$. In particular a four-prime term
has a three-prime cofactor and a varying prime, with $n+m=N$ unchanged.

\begin{proof}[Proof of~\eqref{sw:pointwise}]
For $G\ge0$, $\sum_{a\ge2,\,p\ \mathrm{prime}:\,ap=n}|L_a(p)|G(n)=|E(n)|G(n)$
even when $E(n)=0$. Thus the original pointwise majorants control errors and
exceptional sets without an extra $\omega(n)$.

With $m=N-ap$ replace $\Lambda(m)+E(m)$ by $2F(m)$, exactly for squarefree $m$.
Repeated primes $\le L^{1000}$ cost $O_w(M(\ell/L)^{\al})$ by~\eqref{small}.
Larger repeated primes affect $O(NL^{-1000})$ integers, costing $O_w(NL^{-400})$
by Cauchy--Schwarz, $B(j)\ll L\tau(j)$ and the fourth divisor moment.
Absolute values cover the supremum in~\eqref{sw:norm}.

Choose $0<\delta<1$ with $\al\delta<\epsilon$, $Z=\exp(L^\delta)$ and $\eta=L^{-1+\delta}$. Restrict
$ap$ to $P^-(ap)>Z$ at cost $O_w(M\eta^{\al})$ by~\eqref{small} and~\eqref{single}, including the
constant term. Then $a,p>Z$. By~\eqref{triangle}, replacing $F(m)$ by
$2F_{\sqrt m e^{-u}}(m)-F_{\sqrt m e^{-2u}}(m)$ with $u=B_0\ell$ costs
$O_w(M(u/L)^{\al})$. Take $B_0$ large in terms of Lemma~\ref{sw:disp}.
All errors are admissible in~\eqref{sw:pointwise}.

By finiteness, a uniform bound for signed sums with independently chosen
intervals and signs controls the sum of suprema. In Lemma~\ref{sw:disp} take
\[
 b_a(p)=\sigma_a\one_{p\in I_a}w(ap/N)L_a(p)
        \one_{(ap,N)=1}\one_{P^-(ap)>Z},
 \qquad \sigma_a\in\{-1,1\}.
\]
The weight vanishes unless $a$ is squarefree and $(a,N)=1$.
For such $a$ and $p\nmid a$, $\Lambda(ap)=0$ and
\[
 E(ap)=2\sum_{d\mid a}\mu(d)
 \left[\left(\tfrac12\log(ap)-\log d\right)_+
       -\left(\tfrac12\log(ap)-\log d-\log p\right)_+\right].
\]
For real $p$ this expression has norm plus variation $O(L\tau(a))$ on the block.
The denominator is $1+\omega(a)$. Zeroing primes dividing $aN$ adds $O(L)$ jumps
of size $O(L\tau(a))$. The smooth factor and interval and roughness tests have
bounded norm and variation, giving $O_w(L^2\tau(a))$ overall, also for absolute weights.

For $v=u,2u$ expand $F_{\sqrt{N-j}e^{-v}}(N-j)$ over $d\mid N-j$. Then $d\le\sqrt N e^{-v}$
on the support and $(d,N)=1$ since $(j,N)=1$. Each coefficient
$c_d(j)=\mu(d)\log_+(\sqrt{N-j}/(de^v))$ has norm plus variation $O(L)$.
For large $B_0$, \eqref{sw:BVeq} and partial summation in $j$ give, up to $O_{w,\epsilon}(NL^{-5})$,
\begin{equation}\label{sw:principal}
 \sum_j b(j)
 \sum_{\substack{(d,N)=1\\(d,j)=1}}\frac{c_d(j)}{\ph(d)}.
\end{equation}
To remove $(d,j)=1$, use $\sum_{p\mid d,\,d\le\sqrt N}\mu^2(d)/\ph(d)\ll L/(p-1)$
for each $p\mid j$. Since $p>Z$ and $\omega(j)\ll L$, the cost including the logarithmic
multiplier and summation of $|b(j)|\ll L\tau(j)$ is $O_A(NL^{-A})$ for any fixed $A$.
By \eqref{pnt2} with $Y=\sqrt{N-j}e^{-v}$, \eqref{sw:principal} thus gives
$\SG(N)\sum b(j)$ to the required precision for either $v$. The cutoff coefficients
$2,-1$ sum to one. Restoring the factor two from $\Lambda+E=2F$ on squarefree
integers gives the constant in~\eqref{sw:pointwise}.
\end{proof}

\section{Factor Proportions and Two Sufficient Inequalities}\label{sec:shapes}

For $k\ge2$ equip the ordered simplex $0<x_1<\cdots<x_k$, $\sum_i x_i=1$ with
$\dd\nu_k=\dd x_1\cdots\dd x_{k-1}/(x_1\cdots x_k)$. Write $\nu$ for the disjoint sum.
For squarefree composites $n=\prod_i p_i$ take $x_i=\log p_i/\log n$ and set
\[
 e_k(x)=2\sum_{J\subseteq\{1,\dots,k\}}(-1)^{|J|}
 (1/2-\textstyle\sum_{j\in J}x_j)_+ .
\]
Then $e_k(x)=E(n)/\log n$. Write $e_*$ for the function on the union and
$I_k=\int e_k\,\dd\nu_k$. Each $e_k$ extends continuously to equal coordinates
and vanishes for odd $k\ge3$ by~\eqref{parity} or complementary pairing.

For primes $p<q$, $e_2(x)=2x_1$, equivalently $E(pq)=2\log p$. For four
ordered factors with $x_i=\log p_i/\log j$,
\begin{equation}\label{four}
 \frac{E(j)}{\log j}=-4\max\{0,\min(x_1,1/2-x_4)\}.
\end{equation}
If $x_4\ge1/2$, the alternating affine sum over the other three factors vanishes.
Otherwise $12,13$ and the smaller of $14,23$ give \eqref{four}, with zero
contribution at equality. For six factors $e_6=2$ at equal proportions and
$-0.04$ at $(0.1,0.1,0.1,0.1,0.11,0.49)$. Both signs persist on open sets by continuity.

\subsection{Evaluation of the Constants}
For even $k\ge2$ replacing $1$ by $\sum x_i$ extends $e_k$ homogeneously to the
positive orthant. The affine part cancels, giving
\[
 e_k(x)=\frac12\sum_{J\subseteq[k]}(-1)^{|J|}
       \left|\sum_i x_i-2\sum_{i\in J}x_i\right|.
\]
Integrate against $\prod_i e^{-x_i}\dd x_i/x_i$ and divide by $k!$.
Symmetry and the radial integral $\int_0^\infty e^{-t}\dd t=1$ give $I_k$.
Pairing subsets differing at a smallest coordinate gives $|e_k|\le2^k\min x_i$.
On the ordered simplex this cancels the first denominator and $1/x_k\le k$,
so successive integration in $x_1,\ldots,x_{k-1}$ gives absolute convergence.

Use $|y|=(2/\pi)\int_0^\infty(1-\cos(ty))\dd t/t^2$. The alternating cosine sum is the real part of
$\prod_i 2i\sin(tx_i)$. Fubini after taking the alternating sum is justified by $\int_0^\infty
e^{-x}|\sin(tx)|\dd x/x\ll \min(t,1+\log(1+t))$. Since $\int_0^\infty e^{-x}\sin(tx)\dd x/x$ equals
$\arctan t$, we obtain
\[
 I_{2k}=\frac{(-1)^{k+1}}{\pi(2k)!}
  \int_0^\infty (2\arctan t)^{2k}\frac{\dd t}{t^2}
  =\frac{(-1)^{k+1}}{\pi(2k-1)!}
    \int_0^\pi u^{2k-1}\cot(u/2)\dd u .
\]
The last step is integration by parts. Thus
\begin{equation}\label{sw:integrals}
 I_2=2\log2,\qquad I_4=\frac32\zeta(3)-\frac{\pi^2}3\log2 .
\end{equation}
For the second value use $\cot(u/2)=2(\log\sin(u/2))'$ and the series
$\log(2\sin(u/2))=-\sum_{j\ge1}\cos(ju)/j$, initially with Abel damping. With
$C_m(j)=\int_0^\pi u^m\cos(ju)\dd u$, two integrations by parts give $C_2(j)=2\pi(-1)^j/j^2$
and generally
\[
 C_m(j)=\frac{m\pi^{m-1}(-1)^j}{j^2}
       -\frac{m(m-1)}{j^2}C_{m-2}(j)
\]
for even $m\ge2$, $j\ge1$, with $C_0(j)=0$. For $m=2k-2$,
\begin{equation}\label{eq:cosseries}
 |I_{2k}|=\frac{2}{\pi m!}
 \left(\frac{\pi^{m+1}\log 2}{m+1}
       +\sum_{j\ge1}\frac{C_m(j)}j\right).
\end{equation}
Indeed, integrate by parts against $\log(2\sin(u/2))$ and apply the series above.
The Abel means are $O(1+|\log u|)$ on $(0,\pi]$, permitting passage to the limit.
For $m=4$ this yields
\begin{equation}\label{eq:sixconst}
 I_6=\frac{\pi^4\log 2}{60}-\frac{\pi^2\zeta(3)}4+\frac{15}{8}\zeta(5).
\end{equation}
Equation~\eqref{eq:cosseries} gives the following strict rational lower bounds.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$I_2$&$-I_4$&$I_6$&$-I_8$&$I_{10}$&$-I_{12}$\\
\midrule
$1.386294$&$0.477277$&$0.103596$&$0.013755$&$0.001214$&$0.000076$\\
\bottomrule
\end{tabular}
\end{center}
For $m\ge2$ the recurrence and $|C_{m-2}(j)|\le\pi^{m-1}/(m-1)$ give
$|C_m(j)|\le 2m\pi^{m-1}/j^2$. Truncating \eqref{eq:cosseries} at $j=10^5$ thus
costs at most $2m\pi^{m-2}/(m!\,10^{10})$. Alternatively, reduce by recurrence to
a finite linear combination of alternating zeta series and bound their remainders.
For $\log 2=2\operatorname{arctanh}(1/3)$ and
$\pi=16\arctan(1/5)-4\arctan(1/239)$, twenty terms per series suffice with
geometric or alternating remainder bounds. In particular $0.477277<-I_4<0.477278$.

\subsection{One-Variable Masses}
In the notation of~\eqref{eq:AH}, $t=I_2+I_4$ and $h=1-t$. We claim
\begin{equation}\label{sw:first}
 s_N(A)=t c_w N+o_w(N),\qquad s_N(E)=c_wN+o_w(N).
\end{equation}
For $A$ restrict to $P^-(n)>n^\eta$ at cost $O_w(N\eta^{\al})$ by~\eqref{single}.
For $k=2,4$ the prime number theorem in fixed interior boxes gives density
$e_k\,\dd\nu_k$. Indeed, taking logarithms and normalizing by their sum for $v=\prod p_i$
transforms $\prod\dd p_i/\log p_i$ into $(\dd v/\log v)\dd\nu_k$ on the ordered
domain, cancelling the weight's $\log v$. Successive partial summation gives the
integral on this compact region with piecewise smooth boundaries. Counting multiples
bounds repeated primes and factors of $N$ by $o_\eta(N)$. Let $\eta\to0$, using
$|e_k|\le2^k\min x_i$ from subset pairing for convergence.

For $E$ use the squarefree replacement of Section~\ref{sw:BV} with~\eqref{single}.
Expand $F$ in divisors, imposing the unit condition on the cofactor. Partial summation
costs $O_w(\sqrt N\tau(N)L)$ and gives main density
\[
 \frac{\ph(N)}N\sum_{(d,N)=1}\frac{\mu(d)}d\log_+(\sqrt n/d)
 =1+O_{w,A}(L^{-A})
\]
by~\eqref{pnt1}. Subtract the prime number theorem for $\Lambda$ from twice this evaluation. All
assertions hold also after reflection. In particular $s_N(H)=h c_w N+o_w(N)$.

\subsection{Separating Lengths Two and Four}
Define $\Bcal=C(A,A)$ and $\Rcal=C(E,E)-\Bcal$. We consider the simultaneous bounds
\begin{equation}\label{sw:target}
 \Bcal\ge 0.30M,\qquad \Rcal\ge-0.20M .
\end{equation}
By~\eqref{signeq} and~\eqref{eq:bridge} these would imply
\[
 R_w(N)\ge (0.10-o_w(1))M,\qquad
 T_{\sqrt N}(N)\le (0.90+o_w(1))M .
\]
Any fixed lower bounds summing to a positive multiple of $M$ would suffice.
We assume neither bound pointwise.

\begin{corollary}\label{sw:cor}
Put $Z_A=C(A,\Lambda+H)$, $Z_H=C(\Lambda,H)+C(H,\Lambda)+C(H,H)$. For every sufficiently large even $N$,
\begin{align}
 \Bcal &=2tM-Z_A+o_w(M),\label{sw:one}\\
 \Rcal &=4hM-Z_H+o_w(M).\label{sw:two}
\end{align}
In particular a fixed positive saving below each of the following thresholds suffices for \eqref{sw:target}.
\[
 \frac{Z_A}M<2t-0.3=1.5180337891\ldots,\qquad
 \frac{Z_H}M<4h+0.2=0.5639324217\ldots .
\]
\end{corollary}

\begin{proof}
For $a\in\mathcal A$ and the full prime interval, \eqref{sw:switch},
\eqref{sw:pointwise} and \eqref{sw:first} give
$C(A,\Lambda)+C(A,A)+C(A,H)=2tM+o_w(M)$.
For $a\in\mathcal H$ they give $C(H,\Lambda+E)=2hM+o_w(M)$ and its reflection.
Use $\Rcal=C(H,E)+C(E,H)-C(H,H)$, retaining argument order since $w$ has asymmetric support.
\end{proof}

\paragraph{The precise errors in the two inequalities.}
Sum the inner discrepancies in~\eqref{sw:norm} over full intervals, writing
\[
 X_A=C(A,\Lambda)-\SG(N)s_N(A),\qquad
 X_H=C(H,\Lambda)-\SG(N)s_N(H)
\]
and $Y_A=C(A,H)-h\SG(N)s_N(A)$. By~\eqref{sw:first},
\eqref{sw:one} and the mixed estimate for $H$,
\begin{align}
 \Bcal&=t^2 M-X_A-Y_A+o_w(M),\label{sw:xb}\\
 \Rcal&=(1-t^2)M-X_H+Y_A+o_w(M).\label{sw:xr}
\end{align}
Indeed $\Rcal=C(H,E)+C(A,H)$. Addition cancels $Y_A$, losing the distinction
between the targets. It suffices to prove
\begin{equation}\label{sw:suff}
 \Dcal(\Lambda;1)+\Dcal_{\mathcal A}(H;h)\le 0.37M
\end{equation}
for all large even $N$. The left side bounds $|X_A|+|X_H|+|Y_A|$, and the margins
are $t^2-0.3=0.5263117\ldots$ and $1-t^2+0.2=0.3736882\ldots$. Thus \eqref{sw:suff}
is stronger than necessary. Theorem~\ref{th:switch} controls only $\Lambda+E$ pointwise.

\paragraph{A second-moment formulation.}
Let $W_a=\SG(N)\sum_p w(ap/N)|L_a(p)|$ with the restrictions in~\eqref{sw:norm}. Let $d_a$ be the sum
of the two row suprema in~\eqref{sw:suff}, the second taken as zero off $\mathcal A$. Then $\sum
W_a\ll_w M$ by~\eqref{single} at $\eta=1$. Cauchy--Schwarz gives
\[
 \left(\sum_a d_a\right)^2\le \sum_a W_a
 \sum_{a:W_a>0}\frac{d_a^2}{W_a}.
\]
A pointwise bound $0.37^2 M^2$ for this product suffices. Squaring correlates
independently varying primes $p,p'$ with common cofactor $a$, a term absent from
the large sieve for the combined weight.

\section{Maximal Cofactor Sums in Short Intervals}\label{sh:sec}

We average over targets, allowing the prime interval and cofactor cutoff to vary independently
with each target. The length exponent comes from the local minor-arc estimate of
Matom\"aki, Radziwi\l\l\ and Tao~\cite[Proposition 3.4]{shMRT}.

For $K\ge1$ and $Y_K$ as in~\eqref{eq:TK}, write
$T_{K,I}(N)=\sum_{p\in I,\,p<N}(\log p)Y_K(N-p)$ over primes. This includes odd $N$.
Let $H_0$ denote interval length, $L_X=\log X$ and $K_X=X\exp(-L_X^{\kappa_0})$.

\begin{theorem}\label{sh:max}
Fix $0<\kappa_0<1$, $\epsilon>0$ and $B>0$. Uniformly for $X^{8/33+\epsilon}\le H_0\le X$,
\begin{equation}\label{sh:bound}
 \sum_{X<N\le X+H_0}\
 \sup_{\substack{1\le K\le K_X\\ I\subset (X/4,2X]}}
 |T_{K,I}(N)|^2
 \ll_{\kappa_0,\epsilon,B} H_0X^2 L_X^{-B},
\end{equation}
where $I$ ranges over intervals. The estimate holds also for $T_K(N)$ with the fixed smooth weight
$w(p/N)$, with the implied constant allowed to depend on $w$.
\end{theorem}

\begin{proof}
For $0\le t\le\log K_X$ put
\[
 g_t(m)=\one_{1\le m\le 2X}\sum_{\substack{k\mid m\\ k<e^t}}\mu(m/k),
 \qquad
 D_{t,I}(N)=\sum_{p\in I}(\log p)g_t(N-p).
\]
Set $g_t=0$ outside $[1,2X]$, including at zero.
Since $T_{K,I}(N)=\int_0^{\log K}D_{t,I}(N)\dd t$, Cauchy--Schwarz gives
\[
 \sup_{K,I}|T_{K,I}(N)|^2
 \le L_X\int_0^{\log K_X}\sup_I |D_{t,I}(N)|^2\dd t.
\]
It suffices to save arbitrary powers of $L_X$ for the summed integrand, uniformly in $t$.

Use the transform $\widehat g(\theta)=\sum_m g(m)e(m\theta)$, where $e(y)=\exp(2\pi i y)$ and
$\theta\in\mathbb R/\mathbb Z$. For each $A>0$,
\begin{equation}\label{sh:g}
 \sum_m |g_t(m)|^2\ll XL_X^3,\qquad
 \sup_\theta|\widehat g_t(\theta)|\ll_{A,\kappa_0}XL_X^{-A}.
\end{equation}
The divisor second moment gives the first bound. In
$\widehat g_t(\theta)=\sum_{k<e^t}\sum_{b\le2X/k}\mu(b)e(bk\theta)$
apply Davenport's uniform bound~\cite{shDav} to the inner sum. This is the linear case of B.~Huang~\cite[preprint, (1.1)]{BHuang}
($k=1$ in his notation).
Take $A'>(A+1)/\kappa_0$, since $\log(2X/k)\ge L_X^{\kappa_0}$ and $\sum_{k\le X}1/k\ll L_X$.

Counting proper prime powers with the divisor bound permits replacing primes in
$D_{t,I}$ by $\Lambda$ at cost $O(X^{1/2+o(1)})$ per $N$, uniformly in $t,I$.
Modulo $P=4\lceil X\rceil$, the geometric sum bounds the normalized Fourier
coefficients of $\one_I$ by $O((1+|j|)^{-1})$ for $-P/2<j\le P/2$.
Taking absolute values before $\sup_I$ costs $O(L_X)$ in $\ell^2$ by the triangle
inequality. Splitting $(X/4,2X]$ into three dyadic intervals reduces matters to bounding
\[
 \sum_{X<N\le X+H_0}
 \left|\sum_{n+m=N} f(n)e(jn/P)g_t(m)\right|^2,
 \qquad f(n)=\Lambda(n)\one_{Y<n\le2Y},
\]
uniformly in $j$, for $Y=X/4,X/2,X$.

\paragraph{Local Fourier estimate.}
For every $A_0>0$ choose $B_1,B_2$ sufficiently large, and take $\mathfrak M$ to be the union of arcs
of radius $L_X^{B_2}/X$ about reduced fractions of denominator at most $L_X^{B_1}$. Put $\mathfrak
m=(\mathbb R/\mathbb Z)\setminus\mathfrak M$. We use
\begin{equation}\label{sh:minor}
 \sup_{\alpha\in\mathbb R/\mathbb Z}
 \int_{\substack{\|\theta-\alpha\|\le 1/(2H_0)\\\theta\in\mathfrak m}}
 |\widehat f(\theta)|^2\dd\theta\ll_{\epsilon,A_0}X L_X^{-A_0},
\end{equation}
where $\|x\|$ denotes distance to the nearest integer. Fix small $0<\epsilon'<\epsilon$
and $Q=(\log Y)^{B_0}$ with $B_0$ large as in~\cite[Proposition 3.4]{shMRT}.
Dirichlet approximation gives $\alpha=a/q+\beta$ modulo one with $(a,q)=1$, $q\le Q$,
$|\beta|\le1/(qQ)$. If $|\beta|\le Y^{-1/6-\epsilon'}$, the interval lies within
$2Y^{-1/6-\epsilon'}$ of $a/q$. Take $B_1>B_0$ and $B_2$ above the inner exclusion
exponent in~\cite[(62)]{shMRT}. That estimate covers the portion outside $\mathfrak M$.
For larger $|\beta|$ apply~\cite[(63)]{shMRT} with $\sigma=8/33$, since
$1/H_0\ll Y^{-8/33-\epsilon'}$. This proves \eqref{sh:minor} at all three scales.

\paragraph{Restriction to the target interval.}
Write $F_j(\theta)=\widehat f(\theta+j/P)$ and translate the arcs by $-j/P$. Let $U$ denote $F_j$
restricted to the translated minor arcs. For any bounded $V$ on the circle,
\begin{align}
 &\sum_{X<N\le X+H_0}
 \left|\int_0^1 U(\theta)V(\theta)e(-N\theta)\dd\theta\right|^2 \notag\\
 &\hspace{12mm}\ll H_0
 \left(\sup_\alpha\int_{\|\theta-\alpha\|\le1/(2H_0)}
                   |U(\theta)|^2\dd\theta\right)
 \int_0^1|V(\phi)|^2\dd\phi .\label{sh:loc}
\end{align}
Indeed, majorize the interval indicator by a constant times
$\big(\sin(\pi y)/(\pi y)\big)^2$ evaluated at $y=(N-X-H_0/2)/(2H_0)$, with the continuous value at zero.
By Poisson summation the Fourier kernel of this sequence in $N$ has size $O(H_0)$ and support
$\|\theta-\phi\|\le1/(2H_0)$. Expanding the square and using
\[
 2|U(\theta)V(\theta)U(\phi)V(\phi)|
 \le |U(\theta)V(\phi)|^2+|U(\phi)V(\theta)|^2
\]
proves \eqref{sh:loc}.

Apply \eqref{sh:loc} with $V=\widehat g_t$. Translation invariance, \eqref{sh:minor},
Parseval and \eqref{sh:g} bound the minor-arc contribution by $O(H_0X^2 L_X^{3-A_0})$.
The translated major arcs have measure $O(L_X^{2B_1+B_2}/X)$.
Since $\int_0^1|F_j|^2\ll XL_X^2$, their integral of $|F_j|$ is
$\ll L_X^{1+B_1+B_2/2}$. Using the supremum in~\eqref{sh:g} for each $N$, then
squaring and summing, gives $\ll H_0X^2 L_X^{2+2B_1+B_2-2A}$. To absorb the
combined $O(L_X^4)$ loss from both maxima take $A_0>B+7$, fix $B_1,B_2$, then take
$2A>B+6+2B_1+B_2$. Partial summation gives the smooth case since $w(p/N)$ has
uniformly bounded variation and support in $(X/4,2X]$.
\end{proof}

\subsection{Consequences for Prime Pairs and Signed Composites}

The full prime sum~\eqref{sh:full} follows from Matom\"aki, Radziwi\l\l\ and
Tao~\cite[Theorem~1.3(iv)]{shMRT}. Removing proper prime powers from their two
$\Lambda$ weights costs $O(\sqrt X\log^2 X)$ per target. Take a saving exponent
above $\max(A,D)$ and small $0<\epsilon'<\epsilon$. If $H_0>X^{1-\epsilon'}$,
split into $\lceil H_0/X^{1-\epsilon'}\rceil$ equal parts of lengths between
$\tfrac12X^{1-\epsilon'}$ and $X^{1-\epsilon'}$. Apply the theorem at each left
endpoint with $\epsilon'$ replacing $\epsilon$ and sum the exceptional counts.
See also Perelli and Pintz~\cite{PP} on the short-interval asymptotic and
Mikawa~\cite{Mik} on exceptions to representability. To illustrate the maxima,
we derive both prime sums from Theorem~\ref{sh:max}.

\begin{corollary}\label{sh:cor}
Under the hypotheses on $X,H_0,\epsilon$ of Theorem~\ref{sh:max}, for any $A,D>0$ all but
$O_{A,D,\epsilon,w}(H_0 L_X^{-D})$ even $N\in(X,X+H_0]$ satisfy
\begin{align}
 R_w(N)&=M+O_{A,w}(NL^{-A}),\label{sh:smooth}\\
 \sum_{\substack{p+q=N\\p,q\ {\rm prime}}}(\log p)(\log q)
 &=\SG(N)N+O_A(NL^{-A}),\label{sh:full}\\
 C(E,E)&=M+O_w\big(M\Phi(\ell/L)\big).\label{sh:signed}
\end{align}
\end{corollary}

\begin{proof}
Take $K=N^{2/3}$ and $W_N(p)=w(p/N)$ or $\one_{N/2<p<N}$, with prime cofactor
sum $T_K[W_N]$. For $m=N-p>1$ use $Y_K(m)=F_{m/K}(m)-\Lambda(m)$ from~\eqref{eq:YK}.
The weighted endpoint $m=1$ costs $O(L^2)$. For $m\le N^{5/6}$ the divisor term
costs $O(N^{5/6+o(1)})$ by the divisor bound. Otherwise $N^{1/6}<m/K\le N^{1/3}$,
so relevant divisors $d\le N^{1/3}$ are coprime to $N$, since otherwise $p\mid d$.
For fixed $d$ the function
\[
 t\longmapsto W_N(t)\one_{N-t>N^{5/6}}
       \left(\log\frac{N-t}{Kd}\right)_+
 \quad (0<t<N)
\]
has supremum plus total variation $O_w(L)$. Applying the maximal Bombieri--Vinogradov theorem and
partial summation to $p\equiv N\bmod d$ gives for the divisor contribution
\[
 \int_{N^{5/6}}^N W_N(N-m)
 \sum_{(d,N)=1}\frac{\mu(d)}{\ph(d)}
             \left(\log\frac{m}{Kd}\right)_+\dd m
 +O_{A,w}(NL^{-A}).
\]
Increase the distribution saving to absorb fixed log losses. In the von Mangoldt
formulation reversing the divisor sum bounds proper prime powers by $O(N^{1/2+o(1)})$.
By \eqref{pnt2} with $c=1/7$ the inner sum is uniformly $\SG(N)+O_A(L^{-A})$.
Thus the prime-pair sum with first weight $W_N$ is
\[
 \SG(N)\int_0^N W_N(t)\dd t-T_K[W_N]+O_{A,w}(NL^{-A}),
\]
since removing proper prime powers from $\Lambda(m)$ costs $O(N^{1/2+o(1)})$.
The integrals are $c_wN$ and $N/2$. The second sum is half the ordered sum up to
$O(L^2)$ from the diagonal. In Theorem~\ref{sh:max} take $\kappa_0=1/2$, so eventually
$K=N^{2/3}\le K_X$. Set $A'=\max(A,1)$. Chebyshev's inequality with $B>2A'+D$
gives~\eqref{sh:smooth} and~\eqref{sh:full} with exponent $A'$. Since
$L^{-1}=o(\Phi(\ell/L))$, Proposition~\ref{prop:sharp} now gives~\eqref{sh:signed}.
\end{proof}

\section{Separating the Cofactor Sums outside an Exceptional Set}\label{sw:ae}
For almost all even integers we prove \eqref{sw:suff} with any fixed positive
constant replacing $0.37$ and independent prime intervals in each row.

Let $X<N\le2X$ and put $L_X=\log X$, $J_X=[X/4,2X]$. We use sequences supported in $J_X$ and the
transform $\widehat g(\theta)=\sum_j g(j)e(j\theta)$ with $e(t)=\exp(2\pi i t)$.
\subsection{A Uniform Exponential Sum}
The cofactor identity compares $E$ and $\Lambda$ in Fourier sums with unrestricted factor counts.

\begin{lemma}[The unrestricted signed difference]\label{lem:Fourier}
Uniformly for intervals $I\subset J_X$, real $\theta$ and every fixed $A>0$,
\[
 \left|\sum_{j\in I}(E(j)-\Lambda(j))e(j\theta)\right|\ll_A XL_X^{-A}.
\]
\end{lemma}
\begin{proof}
We have $E-\Lambda=2\mu^2(F-\Lambda)+(\mu^2-1)\Lambda$. The last term costs
$O(X^{1/2}L_X^2)$ by counting proper prime powers. By~\eqref{eq:YK} with $K=\sqrt j$,
\[
 2\mu^2(j)(F(j)-\Lambda(j))
 =\sum_{\substack{kb=j\\k<b}}\mu^2(k)\mu(b)\one_{(b,k)=1}\log(b/k).
\]
Checking on prime powers gives
$\mu(b)\one_{(b,k)=1}=\sum_{d\mid b,\,\rad(d)\mid k}\mu(b/d)$.
Put $b=dt$, so $k\le\sqrt{2X}$. For $d\le X^{1/4}$, $t$ ranges over one interval
in $[\sqrt X/(2d),2X/(kd)]$, hence $\log t\gg L_X$. Davenport's estimate~\cite{shDav}
for $\mu(t)e(kd\theta t)$ and partial summation against $\log(dt/k)$ give
$O_B(XL_X^{1-B}/(kd))$ per $k,d$ for arbitrary fixed $B$. Both harmonic sums
together cost $O(L_X^2)$.

For larger $d$ count trivially by $2X/(kd)$ and sum first over $k$ divisible
by $\rad(d)$, giving
\[
 \ll XL_X^2\sum_{d>X^{1/4}}\frac1{d\,\rad(d)}
 \le X^{7/8}L_X^2\sum_{d\ge1}\frac1{\sqrt d\,\rad(d)} .
\]
The last series converges since its Euler factors are $1+1/(p(\sqrt p-1))$.
Take $B>A+3$.
\end{proof}

\subsection{Dispersion for Cofactors up to a Logarithmic Cutoff}
Retaining divisor weights lets the switched prime exceed just a power of $\log X$.
We use a mean-square estimate for the complementary sequence.

\begin{lemma}[Maximal cofactor dispersion]\label{sw:flat}
Suppose $g$ is supported on $J_X$, $\|g\|_2^2\le XL_X^C$ and
for each fixed $A>0$ we have
\begin{equation}\label{sw:flatass}
 \sup_\theta|\widehat g(\theta)|\ll_A XL_X^{-A}.
\end{equation}
Let $u_a(p)$ be coefficients
on primes, supported on $ap\in J_X$, with $|u_a(p)|\le L_X^C\tau(a)^C$. Both $g$ and the
coefficients may depend on $X$ but are independent of the target $N$.
For each $D,D_0>0$ there is $K_0=K_0(C,D,D_0)$ such that, for any fixed $K\ge K_0$,
\begin{equation}\label{sw:flatrow}
 \sum_{a\le X/L_X^K}\sup_I
 \left|\sum_{p\in I}w(ap/N)u_a(p)g(N-ap)\right|\ll XL_X^{-D}
\end{equation}
outside $O(XL_X^{-D_0})$ integers $N\in(X,2X]$. The supremum is over intervals.
The exceptional set may depend on the coefficient system.
The constants may depend on $w$, the fixed exponents and the bounds in~\eqref{sw:flatass}.
\end{lemma}
\begin{proof}
Partial summation removes $w$ at bounded cost. Extend $u_a$ by zero off the primes.
A prime interval corresponds to an interval of $m=N-ap$. Pad $J_X$ by zeros to an
interval of dyadic length $\asymp X$. For any dyadic piece $I'$ write
$g_{I'}=g\one_{I'}$ and $C_v(t)=\sum_j v(j+t)\overline{v(j)}$.
Expanding the square and using the relation $m'-m=a(p-p')$ gives
\begin{equation}\label{sw:square}
 \sum_{N\in\mathbb Z}\left|\sum_{ap+m=N}u_a(p)g_{I'}(m)\right|^2
  =\sum_{k\in\mathbb Z}C_{u_a}(k)\overline{C_{g_{I'}}(ak)} .
\end{equation}
For $a\asymp U$, $|C_{u_a}(k)|\ll (X/U)L_X^{2C}\tau(a)^{2C}$, giving a diagonal
sum $\ll XL_X^{O_C(1)}\|g_{I'}\|_2^2$ over $a$. Off the diagonal,
$0<|t|=|ak|<|I'|$. Since $a\mid |t|$, the divisor weight per $t$ is at most
$\tau(|t|)^{2C+1}$. Cauchy--Schwarz, divisor moments and Parseval bound this part by
\[
 \frac{X}{U}L_X^{O_C(1)}|I'|^{1/2}
      \bigg(\sum_t|C_{g_{I'}}(t)|^2\bigg)^{1/2}
 \ll_A\frac{X^2}{U} L_X^{O_C(1)-A}|I'|^{1/2}\|g_{I'}\|_2 .
\]
Indeed $\sum_t|C_{g_{I'}}(t)|^2=\int_0^1|\widehat g_{I'}(\theta)|^4\dd\theta
\le \|\widehat g_{I'}\|_\infty^2\|g_{I'}\|_2^2$, and $\|\widehat g_{I'}\|_\infty\ll L_X\|\widehat g\|_\infty$ by the $L^1$
bound for the Dirichlet kernel. On each scale $\sum_{I'}\|g_{I'}\|_2^2=\|g\|_2^2$
and $\sum_{I'}|I'|^{1/2}\|g_{I'}\|_2\ll X^{1/2}\|g\|_2$.
Every interval decomposes into at most two dyadic pieces per scale.
Cauchy--Schwarz across scales and then over $a$ bounds the squared $\ell^2_N$
norm of the block's sum of suprema by $O_A(L_X^{O_C(1)}(UX^2+X^3L_X^{-A}))$.
Summing norms over blocks with $U\le X/L_X^K$ gives squared norm
$\ll X^3L_X^{O_C(1)}(L_X^{-K}+L_X^{-A})$. Choose $K,A$ to absorb $2D+D_0$
and fixed log losses, then apply Chebyshev's inequality.
\end{proof}

\begin{proof}[Proof of~\eqref{est:diff} and~\eqref{est:separate}]
Put $g=(E-\Lambda)\one_{J_X}$. Its Fourier bound is Lemma~\ref{lem:Fourier} and
$\|g\|_2^2\ll XL_X^5$ since $|E(j)|+\Lambda(j)\ll L_X\tau(j)$ on $J_X$.
In Lemma~\ref{sw:flat} take $D=2$, choose $K\ge\max\{K_0,24\}$, put $Z=L_X^{K+2}$ and take
$u_a(p)=L_a(p)\one_{ap\in J_X}\one_{P^-(ap)>Z}$. This satisfies the coefficient hypothesis
since $\tau(ap)\le2\tau(a)$, and $p>Z$ implies $a\le X/L_X^K$.

At most $O(XL_X/Z)$ indices $n$ share a prime factor $>Z$ with $N$.
Restoring the reduced condition costs $O(XL_X^{10}/\sqrt Z)=O(XL_X^{-2})$
by $\sum_{a\ge2,\,p\ {\rm prime}:\,ap=n}|L_a(p)|=|E(n)|$ and
$\sum_{j\le2X}\tau(j)^4\ll XL_X^{15}$. Indeed, for any $D'$ supported indices
$\mathcal N$, Cauchy--Schwarz gives
\[
 \sum_{n\in\mathcal N}|E(n)g(N-n)|\ll L_X^2\sqrt{D'}\left(\sum_{n\le 2X}\tau(n)^4\right)^{1/2}.
\]
The omitted reduced pairs with $P^-(n)\le Z$ cost
$O(M(\log Z/\log N)^{\al})$ by~\eqref{small}, since $|E|\le 2|F|+\Lambda$ and
$|E-\Lambda|\le 2(2|F|+\Lambda)$. As $\log Z=(K+2)\log L_X$ and $L=\log N\asymp L_X$, this proves \eqref{est:diff}. By the triangle
inequality, each of $2\Dcal(\Lambda;1)$ and $2\Dcal(E;1)$ is at most
$\Dcal(\Lambda+E;2)+\Dcal(E-\Lambda;0)$. Apply \eqref{sw:pointwise} to obtain \eqref{est:separate}.
Only coefficient size enters dispersion, so absolute coefficients work too.
Reflection leaves the proof unchanged.
\end{proof}

\subsection{Separating the Two Shortest Even Lengths}

\paragraph{The Fourier input for factor lists.}
Let $\nu_1$ be unit mass at $1$ for primes. Let $V$ be a finite sum of weights
$(\log j)\psi_k(x)$ on squarefree ordered prime lists with all proportions
bounded below by a fixed $\eta>0$. For bounded piecewise smooth amplitudes satisfying the following
variation condition, $v=\sum\int\psi_k\,\dd\nu_k$ gives
$g=(V-v\Lambda)\one_{J_X}$ satisfying \eqref{sw:flatass}.
Extend each amplitude by zero. Before multiplication by $\log j$, require bounded
total variation in any one factor, uniformly in $X$ and all positive real values
of the other factors. Smooth interior cutoffs, $e_k$ and fixed least-proportion
cuts satisfy this condition. Indeed, fix the other factors with product $c>1$.
As $p$ varies, $y=\log p/\log(cp)$ varies monotonically and the other proportions
are $(1-y)\log p_i/\log c$. On this line segment the finitely many affine pieces
of $e_k$ and ordering and cutoff boundaries ensure bounded variation even after
zero extension.

Approximate $\theta$ by $c/q$ with $q\le Q=\lceil X/L_X^B\rceil$, $(c,q)=1$ and
$|\theta-c/q|\le1/(qQ)$. For $q\le L_X^B$ apply Siegel--Walfisz~\cite[Corollary~11.21, (11.37)]{MV}
in each prime coordinate, replacing the counting measure in each reduced class by
$\dd u/(\ph(q)\log u)$ to arbitrary log accuracy. Successive partial summation
is valid since all factors exceed $X^{\eta/2}$, the amplitudes satisfy the slice
bound and $e((\theta-c/q)j)$ has variation $O(L_X^B)$ per slice. Reciprocal sums
over other factors and residue choices cost fixed log powers per replacement.
Products of uniform units are uniform, giving normalized residue sum $\mu(q)/\ph(q)$.
The substitution in~\eqref{sw:first} gives the same integral as for $v\Lambda$ by~\cite[Corollary~11.19]{MV}.

At $q>L_X^B$ use Vinogradov--Vaughan for $\Lambda$ \cite[Section~17.2, draft Theorem~17.1]{V}. For each list of length at least two,
split one prime from the remaining product into blocks $u\asymp U$, $v'\asymp V'$ with $UV'\asymp X$,
both sizes $\gg X^{\eta/2}$. By Cauchy--Schwarz in the single prime, extending that variable to all
integers after squaring, and by partial summation, the square is bounded by
\[
 \ll L_X^{O(1)}UV'\left(U+
  \sum_{1\le j\le2V'}\min(U,\|j\theta\|^{-1})\right)
 \ll L_X^{O(1)}X^2(1/U+1/V'+1/q+q/X).
\]
Here $\|\cdot\|$ means distance to an integer. The ordered product has bounded multiplicity. Split the
$j$-sum into blocks of length at most $q/2$ and use spacing at least $1/(2q)$ modulo one. Taking $B$
large gives~\eqref{sw:flatass}.

\begin{proof}[Proof of~\eqref{sw:almostrow}]
Fix $0<\eta<1/4$. Put $A^{(\eta)}(m)=A(m)\one_{P^-(m)>m^\eta}$ and let
$t_\eta$ sum the two integrals in~\eqref{sw:integrals} restricted to $x_1>\eta$.
Absolute convergence gives $t_\eta\to t$. Ordering boundaries and $x_1=\eta$
produce finitely many jumps per slice, so the Fourier estimate applies to
$g=(A^{(\eta)}-t_\eta\Lambda)\one_{J_X}$. Apply Lemma~\ref{sw:flat} with $Z,u_a(p)$
as in the proof of \eqref{est:diff}, using $|g|\ll_\eta L_X$ on $J_X$.
As before, restoring the reduced condition costs $O_\eta(XL_X^{-2})$.
Both omitted sets cost $O_w(M\eta^{\al})$ by~\eqref{small}, since eventually
$Z\le N^\eta$ for fixed $\eta$. Using $C(|E|,\Lambda)\ll_w M$ from~\eqref{mass} gives
\[
 \Dcal(A-t\Lambda;0)
 \ll_w M\big(\eta^{\al}+|t-t_\eta|\big)+o_{\eta,w}(M)
\]
outside an exceptional set of the stated order. Use
$\Dcal(A;t)\le \Dcal(A-t\Lambda;0)+|t|\Dcal(\Lambda;1)$ and
$\Dcal(H;h)\le\Dcal(E;1)+\Dcal(A;t)$. First choose $\eta$ small in terms
of the prescribed tolerance and then use~\eqref{est:separate} for sufficiently
large $X$. The proof includes both orientations and both coefficients.
\end{proof}

\paragraph{Where the pointwise argument fails.}
Before summation in~\eqref{sw:square} the square contains
$u_a(p)\overline{u_a(p')}\,g(N-ap)\overline{g(N-ap')}$.
Summing over $N$ turns the last two factors into an autocorrelation at spacing
$a(p-p')$. At fixed $N$ the starting point depends on both primes and $a$.
The average cannot control a selected $N$, since even savings of every fixed
power of $\log X$ allow isolated exceptions.

\subsection{A Stronger Transfer on Dyadic Intervals}
\begin{corollary}\label{co:dyadic}
For fixed $A,D_0>0$ and all but $O_{A,D_0,w}(XL_X^{-D_0})$ even $N\in(X,2X]$,
\begin{equation}\label{dyad:main}
 C(E,E)=R_w(N)+O_{A,D_0,w}(XL_X^{-A})
       =M+O_{A,D_0,w}(XL_X^{-A}).
\end{equation}
\end{corollary}
\begin{proof}
Write $C(E,E)-C(\Lambda,\Lambda)=C(E-\Lambda,E)+C(\Lambda,E-\Lambda)$.
Restrict both slots to $J_X$. Put $g=(E-\Lambda)\one_{J_X}$ and denote the
other sequence by $v$, with $\|v\|_2^2\ll XL_X^5$ by the divisor second moment.
On $n+m=N$ expand the reduced condition as $\sum_{r\mid n,\,r\mid m}\mu(r)$
and split at $R=L_X^B$.

For $r\le R$, the Fourier transform of $g$ restricted to multiples of $r$ is
$r^{-1}\sum_{i=0}^{r-1}\widehat g(\theta+i/r)$. Thus Lemma~\ref{lem:Fourier}
still applies. Restriction does not increase the $\ell^2$ norm of $v$.
For each $N$ expand $w(u/(N/X))$ with period two on $0\le u\le2$ and set $u=n/X$.
The coefficients are $O_w((1+|j|)^{-2})$ uniformly in $N$, since the supports
stay away from the endpoints. Each modulation translates the first transform.
Parseval for each convolution and the triangle inequality over $j$ bound the
$\ell^2_N$ norm for one $r$ by $O_{w,C}(X^{3/2}L_X^{-C})$ for any fixed $C>0$.

For $r>R$ the absolute cost summed over $N$ is
\[
 \ll_w L_X^2\sum_{R<r\le2X}
 \left(\sum_{j\le2X/r}\tau(rj)\right)^2
 \ll_w X^2 L_X^4 R^{-1/2},
\]
by $\tau(rj)\le\tau(r)\tau(j)$ and $\sum_r\tau(r)^2/r^{3/2}<\infty$.
Choose $B>2(A+D_0+4)$ and then $C>B+A+D_0$. Markov's inequality for the
tail and Chebyshev's inequality for the sum over $r\le R$ give the first
estimate, since proper powers cost $O_w(X^{1/2}L_X^3)$ and a prime in either
support interval cannot divide $N$. Apply \eqref{sh:smooth} with $H_0=X$ for the second.
\end{proof}

For fixed $C>0$, applying Corollary~\ref{co:dyadic} with $D_0+C$ gives
$O(H_0L_X^{-D_0})$ exceptions whenever $H_0\ge X/L_X^C$. The dyadic count alone
does not improve~\eqref{sh:signed} throughout the range of Theorem~\ref{sh:max}.

\section{Positive and Negative Masses}\label{sec:typical}
\subsection{Correlations for Prescribed Factor Proportions}
Let $V_1,V_2$ be fixed sums of the form in Section~\ref{sw:ae} with all proportions
at least $\eta>0$ and the stated slice variation bound. Write $v_1,v_2$ for their shape
integrals. We allow ordering boundaries and the weight $\log j$ on primes (zero
elsewhere), whose integral is one. In density among even $N$,
\begin{equation}\label{sw:typical}
 C(V_1,V_2)=v_1v_2 M+o(M).
\end{equation}
To prove~\eqref{sw:typical}, first omit the coprimality condition and replace $V_1$
by $v_1\Lambda$ on $J_X$. By~\eqref{sw:flatass} the difference has Fourier supremum
$O_B(XL_X^{-B})$ for every $B>0$. The second weight has $\ell^2$ norm
$O(X^{1/2}L_X)$, so Parseval bounds the $\ell^2_N$ error by
$O_B(X^{3/2}L_X^{1-B})$. The same bound holds on replacing $V_2$ by $v_2\Lambda$.
Indeed, to include $w(n/N)$, expand $w(u/(N/X))$ with period two on $[0,2]$
and set $u=n/X$. Each modulation translates a Fourier transform, and the coefficients
are $O_w((1+|j|)^{-2})$ uniformly in $N$, so the triangle inequality sums the bounds.

A shared prime in the original pair divides $N$ and exceeds $X^{\eta/2}$ for large
$X$. Summing over its multiples costs $O(X^{1-\eta/2+o(1)})$ per target.
Proper prime powers cost $O(X^{1/2+o(1)})$, and no prime in either support interval
divides $N$. Chebyshev's inequality with $B>A+1+D_0/2$ and~\eqref{sh:smooth}
give error $O(XL_X^{-A})$ in~\eqref{sw:typical} outside $O(XL_X^{-D_0})$
exceptions for any $A,D_0>0$. Constants may depend on the shapes, $w,A,D_0$.

For either or both weights in $E_2,E_4,(E_6)_+,(-E_6)_+$ we obtain any fixed
tolerance in units of $M$ with the same exceptional count. If the partner is also
listed or is the prime weight, truncate at $P^-(j)>j^\eta$. All these weights are
bounded in modulus by $B(j)$, so~\eqref{small} costs $O_w(M\eta^{\al})$.
The full integrals converge absolutely by Section~\ref{sec:shapes}.

For a fixed shape $V$ against a listed weight, replace $V$ by $v\Lambda$ first.
The listed weight has $\ell^2$ norm $O(X^{1/2}L_X^{5/2})$ by the divisor second
moment, absorbed by increasing the Fourier saving. The fixed shape forces a shared
prime to exceed a fixed power of $X$. After replacement only proper powers need
removal. Truncate against the prime weight as above, choosing $\eta$ first and
then $X$ large. In particular
\[
 \frac{\Bcal}M\longrightarrow t^2,\quad
 \frac{\Rcal}M\longrightarrow 1-t^2,\quad
 -\frac{C(E_2,E_4)+C(E_4,E_2)}M\longrightarrow 2I_2|I_4|>1.32
\]
in this sense. The middle limit uses~\eqref{signeq} and~\eqref{sh:smooth}.
Thus the two orders of the negative contribution from lengths two and four
alone typically exceed $M$ in absolute value.
\subsection{Negative Mass at Even Lengths}\label{sw:negative}
Write $d_r=\int(-e_r)_+\dd\nu_r$ and $p_r=\int(e_r)_+\dd\nu_r$. We prove
\begin{equation}\label{sw:six}
 d_6>0.11408,\quad d_8>0.02200,\quad d_{10}>0.00501,\quad d_{12}>0.00120.
\end{equation}
In particular $p_6=I_6+d_6>0.217676$ by~\eqref{eq:sixconst} and the bounds that follow it.

\paragraph{A region of fixed sign.}
For even $r\ge6$ set $m=r-1$. Take $z_i>0$ with
$s=\sum_{i=1}^m(1-z_i)_+<1$ and put $S=\sum_{i=1}^m z_i$, $t_0=1/(S-1)$.
Define the doubled proportions by $2x_i=t_0z_i$ for $i\le m$ and $2x_r=1-t_0$.
They sum to two. The last is largest since $S-z_i\ge m-1-s>2$. Every two
$z_i$ sum to more than one. Pair $J\cup\{r\}$, $J\subseteq[m]$, with its
complement. Writing $a=1-\sum_{i\in J}z_i$, the two terms contribute
$-(-1)^{|J|}t_0(a_++(-a)_+)$ since $r$ is even. Use
$a_++(-a)_+=2a_+-a$ and cancel the affine part to obtain
\[
 e_r=-2t_0\sum_{J\subseteq[m]}(-1)^{|J|}
 \Big(1-\sum_{i\in J}z_i\Big)_+=-2t_0(1-s).
\]
The first $m$ doubled coordinates determine $t_0$ as their sum minus one, hence
determine $z$. The derivative $t_0(I-t_0 z\mathbf1^{\mathsf T})$ has absolute determinant
$t_0^m|1-t_0 S|=t_0^{m+1}$. Doubling contributes $2^{r-m}=2$ to the reciprocal
measure. Using $t_0^2/(1-t_0)=1/((S-1)(S-2))$ and dividing by $m!$ for ordering gives
\[
 d_r\ge\frac4{m!}\int_{s<1}\frac{1-s}{(S-1)(S-2)}
                   \prod_{i=1}^m\frac{\dd z_i}{z_i}.
\]

\paragraph{Separation of the variables.}
Use the positive integral
\[
 \frac1{(S-1)(S-2)}=\int_0^\infty\!\int_0^1 u e^{(1+v-S)u}\dd v\dd u .
\]
Keep the regions with exactly $k=0,1,2,3$ entries $z_i<1$, putting $z_i=1-b_i$
there, $s=\sum b_i$. The other $n=m-k$ integrals each give
$\mathcal E(u)=\int_u^\infty e^{-x}\dd x/x$. By Tonelli's theorem and symmetry, the
contribution for this $k$ is
\[
 \frac4{k!n!}\int_0^\infty\!\!\int_0^1\!\!\int_{\substack{b_i>0\\s<1}}
 u \mathcal E(u)^n e^{(1+v-k+s)u}\frac{1-s}{\prod_{i=1}^k(1-b_i)}
 \dd^k b\dd v\dd u .
\]
For $k=0$ put $s=0$ and omit the innermost integral.

\paragraph{Elementary lower bounds.}
For $0<u\le1$ we have
\[
 \mathcal E(u)\ge T(u):=\log(1/u)-\frac{289}{500}
                  +u-\frac{u^2}4+\frac{u^3}{18}-\frac{u^4}{96}>0 .
\]
Indeed $(1-x/a)^a\le e^{-x}$ on $[0,a]$ for positive integers $a$. Integrating
the left side against $\dd x/x$ from $u$ to $a$ gives
\[
 \log(a/u)-\sum_{j=1}^a\frac1j+
 \int_0^u\frac{1-(1-x/a)^a}{x}\dd x
\]
by the geometric sum. In the integral use $1-e^{-x}\ge x-x^2/2+x^3/6-x^4/24$.
As $a\to\infty$, the harmonic sum minus $\log a$ tends to Euler's constant,
which is below $289/500$. In fact
$\log(1+1/j)-1/(j+1)\ge 1/(2(j+1)^2)$ by integration, so the constant is at most
$\sum_{j=1}^{32}1/j-5\log2-1/66<4.0585-5(0.69314)-1/66$.
Finally $T$ decreases to $T(1)>0$.

Restrict to $0<u<1$ and set $y=(1+v-k+s)u\ge-2$.
Taylor's formula gives $e^y\ge P_5(y)=\sum_{i=0}^5 y^i/i!$.
Since $P_5'>0$ everywhere, $P_5(y)\ge P_5(-2)=1/15$.
For $k=0,1$ the factor $(1-s)/\prod(1-b_i)$ is one. For $k=2,3$ replace
it by the lower bound $(1-s)\sum_{|\alpha|\le16}b^\alpha$ from the geometric
series, with $\alpha\in\mathbb Z_{\ge0}^k$. Denote the resulting lower
contributions, using $T$ and $P_5$, by $\mathcal Q_{r,k}$.

\paragraph{Exact evaluation.}
The following integers are strict lower bounds for $10^7\mathcal Q_{r,k}$.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$r$ & $k=0$ & $k=1$ & $k=2$ & $k=3$\\
\midrule
6  & 265308 & 604300 & 230567 & 40682\\
8  &  55217 & 115484 &  41870 &  7437\\
10 &  12897 &  26245 &   9343 &  1648\\
12 &   3137 &   6319 &   2234 &   393\\
\bottomrule
\end{tabular}
\end{center}
For the arithmetic let $M_{k,j}$ be the integral of $s^j$ against the
replacement factor in the $b$ variables. Thus $M_{0,j}=\one_{j=0}$ and
$M_{1,j}=1/(j+1)$. For $k=2,3$, slicing at $s$ and using the simplex
monomial integral gives
\[
 M_{k,j}=\sum_{d=0}^{16}
 \frac{[x^d](\sum_{a=0}^{16}a!x^a)^k}
 {(d+k-1)!(d+k+j)(d+k+j+1)} .
\]
Indeed a monomial of degree $d$ contributes
$s^{d+k-1}\prod_i\alpha_i!/(d+k-1)!$ before integration against $s^j(1-s)\dd s$.
Expand $T(u)^n=\sum_{a,h}c_{a,h}u^a\log^h(1/u)$. Integrating $P_5$ in $v$
and using $\int_0^1 u^{i+a+1}\log^h(1/u)\dd u=h!/(i+a+2)^{h+1}$ yields
\[
 \mathcal Q_{r,k}=\frac4{k!n!}\sum_{i=0}^5
 \left(\sum_{j=0}^i
 \frac{(2-k)^{i-j+1}-(1-k)^{i-j+1}}{(i-j+1)!\,j!}M_{k,j}\right)
 \sum_{a,h}\frac{c_{a,h}h!}{(i+a+2)^{h+1}} .
\]
This finite rational formula gives the table. Summing across each row proves~\eqref{sw:six}.

\paragraph{Consequence for the second inequality.}
By the ordinary shape correlations in~\eqref{sw:typical}, the two orders of the negative $2$ by $6$
terms have limiting absolute mass $2 I_2 d_6$ in units of $M$, with $2I_2d_6>0.3162$. Including the
negative terms from the $4$ by $6$ and $6$ by $6$ classes gives
\[
 2(I_2d_6+|I_4|p_6+d_6p_6)>0.5737 .
\]
Thus the second target requires positive terms to be retained even in the typical case.

\subsection{The Limiting Masses}

For the original counting measure put $J_*=\sum_{k\ge2}\int |e_k|\dd\nu_k$.
\begin{theorem}\label{typical}
We have $J_*<\infty$. For every fixed $\eps>0$ and $D_0>0$, all but $O_{w,\eps,D_0}(X/(\log X)^{D_0})$
even integers in $(X,2X]$ satisfy
\begin{equation}\label{typ}
 \left|\frac{P}{M}-\frac{J_*^2+1}{2}\right|<\eps,
 \qquad
 \left|\frac{D}{M}-\frac{J_*^2-1}{2}\right|<\eps.
\end{equation}
In particular, the limiting values of $D/M$ and $P/M$ exceed $2.0068$ and $3.0068$,
respectively.
\end{theorem}
\begin{proof}
For fixed $0<\eta<1/4$ set $U_\eta(j)=|E(j)|\one_{P^-(j)>j^\eta}$ and let
$J_\eta$ denote the restriction of $J_*$ to $x_1>\eta$. Only finitely many lengths
remain. The line parametrization of Section~\ref{sw:ae} gives slice variation
$O_\eta(1)$ for $|e_k|$ including cutoff and ordering jumps, hence $O_\eta(L_X)$
after multiplication by $\log j$. Every prime exceeds $X^{\eta/2}$ for large $X$.
Thus~\eqref{sw:flatass} applies to $U_\eta-J_\eta\Lambda$ on intervals in $[X/4,2X]$.

By the argument for~\eqref{sw:typical}, including the common-prime estimate,
$C(U_\eta,U_\eta)=J_\eta^2 R_w+O_{\eta,w,A}(XL_X^{-A})$ outside the stated
type of exceptional set. For fixed $\eta$ let $X$ grow. Since $R_w/M$ tends to
one by~\eqref{sh:smooth} and $C(U_\eta,U_\eta)\le C(B,B)\ll_w M$
by Theorem~\ref{main}, we get $J_\eta^2\ll_w1$ independently of $\eta$.
Monotone convergence gives $J_\eta\uparrow J_*<\infty$ as $\eta\downarrow0$.
By~\eqref{small},
\[
 0\le (P+D)-C(U_\eta,U_\eta)\ll_w M\eta^{a(1)}.
\]
Choose $\eta$ so this error divided by $M$ and $J_*^2-J_\eta^2$ are sufficiently
small in terms of $\eps$, then let $X$ grow. Combining the estimate for $P+D$
with~\eqref{signeq} proves~\eqref{typ}.
By the integral formula for the $I_{2k}$ in Section~\ref{sec:shapes},
\[
 \sum_{k\ge1}|I_{2k}|=\frac1\pi\int_0^\pi\sinh u\cot(u/2)\dd u,\qquad
 \sum_{k\ge1}I_{2k}=\frac1\pi\int_0^\pi\sin u\cot(u/2)\dd u=1 .
\]
Monotone convergence gives the first equality and absolute convergence justifies
the signed sum. Since $e_4\le0$, we have $d_4=-I_4$. It follows from~\eqref{sw:six} that
\[
 J_*=1+2\sum_{k\ge1}d_{2k}
 >1+2(0.477277+0.11408+0.02200+0.00501+0.00120)=2.239134 .
\]
Consequently $(J_*^2-1)/2>2.0068$.
\end{proof}

Large contributions of both signs are therefore typical. The limits in~\eqref{typ} leave
open the size of their difference at exceptional targets.

\section{Two Changes of Counting Measure}\label{sw:model}
We construct two nonnegative measures satisfying the combined estimate~\eqref{sw:pointwise}
outside a sparse set. Each violates a different bound in~\eqref{sw:target} on a density-one
set of even integers.

\paragraph{Five classes.}
In index order $0,2,4,+,-$, take $\psi_0$ to be the prime indicator. On squarefree integers
choose the other $\psi_i$ as smooth $[0,1]$-valued functions of the proportions, supported compactly
inside the indicated open regions with the prescribed integrals. Set them to zero otherwise.
\begin{center}
\begin{tabular}{@{}clrr@{}}
\toprule
Index & Region & Weight $G_i$ & Shape integral $m_i$\\
\midrule
0 & primes & $\psi_0\Lambda$ & $1$\\
2 & two factors & $\psi_2 E$ & $u=1.386$\\
4 & four factors, $e_4<0$ & $\psi_4 E$ & $-v=-0.477$\\
$+$ & six factors, $e_6>0$ & $\psi_+ E$ & $s=0.163$\\
$-$ & six factors, $e_6<0$ & $\psi_- E$ & $-z=-0.072$\\
\bottomrule
\end{tabular}
\end{center}
The decimals are exact rationals with $u-v+s-z=1$. The strict bounds in~\eqref{sw:integrals}
and~\eqref{sw:six} allow these disjointly supported choices by compact exhaustion and scaling down.

Write $\mathbf m=(1,u,-v,s,-z)^{\mathsf T}$. For a symmetric matrix $T$ with entries in $[0,2]$ satisfying
\begin{equation}\label{sw:matrix}
 T_{00}=0,\qquad T\mathbf m=2\mathbf1,
\end{equation}
weight each pair in $C$ by
\[
 \rho_T(n,m)=1+\sum_{i,j}\psi_i(n)\psi_j(m)(T_{ij}-1).
\]
Here $\mathbf1$ is the column of ones. Disjointness gives $0\le\rho_T\le2$, and $T_{00}=0$
excludes prime pairs. Denote the modified sums by $C_T,\Bcal_T,\Rcal_T$. In the switched statistic
$\Dcal^T$, multiply $V(N-ap)$ by $\rho_T(ap,N-ap)$ and retain the original prediction $v\SG(N)$.

\begin{theorem}\label{sw:models}
There exist two such weights for which, for every fixed $\epsilon\in(0,\al)$ and $D_0>0$ outside
$O_{w,\epsilon,D_0}(X/L_X^{D_0})$ even $N\in(X,2X]$,
\begin{equation}\label{sw:preserve}
 \Dcal^T(\Lambda+E;2)\ll_{w,\epsilon} ML^{-\al+\epsilon}
\end{equation}
in either orientation, with either $L_a(p)$ or $|L_a(p)|$. Their respective limits in density are
\[
\begin{array}{c|rr}
 & \Bcal_T/M & \Rcal_T/M\\ \hline
 T^{(0)}&t^2-0.909^2&-(t^2-0.909^2)\\
 T^{(1)}&t^2-0.909^2+0.351506&-(t^2-0.909^2+0.351506).
\end{array}
\]
Thus, in density, the first measure fails the $0.3$ target while meeting the $-0.2$ target. The second
meets the $0.3$ target while failing the $-0.2$ target.
\end{theorem}
\begin{proof}
For fixed $i$ restrict $g_i(j)=\sum_l(T_{il}-1)G_l(j)$ to $J_X$. Its shape constant,
including primes, vanishes by~\eqref{sw:matrix} and $\sum_l m_l=2$, giving~\eqref{sw:flatass}.
The switched sums change by five terms as in~\eqref{sw:flatrow}, with
$u_a(p)=\one_{ap\in J_X}\psi_i(ap)L_a(p)$ or its absolute value. These coefficients vanish for
prime $ap$. On composite patches each factor is at least $X^\gamma$ for fixed $\gamma>0$, so
$a\le X^{1-\gamma/2}$ for large $X$ and $|u_a(p)|\ll L_X$. Common primes cost a power saving
as in the proof of~\eqref{sw:almostrow}. Lemma~\ref{sw:flat} and Theorem~\ref{th:switch}
give~\eqref{sw:preserve}.

\paragraph{Evaluating the models.}
Let $Q$ be the composite submatrix of $T$ and $c=(u,-v,s,-z)^{\mathsf T}$. The composite rows
require $T_{i0}=2-(Qc)_i$. The prime row requires $c^{\mathsf T}Qc=0$ since $\sum c_i=1$.
By~\eqref{sw:typical} the leading correction at $(i,j)$ is $(T_{ij}-1)m_i m_j M$.
Since $E$ vanishes on primes,
\[
 \frac{C_T(E,E)}M=1+c^{\mathsf T}Qc-1+o(1)=o(1)
\]
in density. Here $C(E,E)/M\to1$ by~\eqref{signeq} and~\eqref{sh:smooth}. For the first
target put $c_A=(u,-v,0,0)^{\mathsf T}$. The same calculation gives
\[
 \frac{\Bcal_T}M=t^2-(u-v)^2+c_A^{\mathsf T}Qc_A+o(1).
\]
This includes the small contribution outside the two- and four-factor patches.

For $T^{(0)}$ take $Q=0$, giving all four prime--composite entries $2$. For $T^{(1)}$ take
\[
 G=2(s^2+z^2)+4z=0.351506,\qquad
 Q=\begin{pmatrix}
 G/u^2&0&0&(2+2z)/u\\
 0&0&2s/v&0\\
 0&2s/v&2&0\\
 (2+2z)/u&0&0&2
 \end{pmatrix}.
\]
Direct multiplication gives
\[
 Qc=\big((2s^2+2z)/u,\ 2s^2/v,\ 0,\ 2\big)^{\mathsf T},
 \qquad c^{\mathsf T}Qc=0,\qquad c_A^{\mathsf T}Qc_A=G .
\]
All entries of $Q$ and $2\mathbf1-Qc$ lie in $[0,2]$.
\end{proof}

The estimate persists if $\rho_T$ also multiplies the comparison term. On the affected
complementary patches $B(m)\gg\log N$ by compactness within each sign region or by primality.
By~\eqref{mass} the extra error is $\ll\SG(N)C(B,B)/L\ll_w M(\log L)/L$.

\paragraph{Interpretation.}
The limits $t^2-0.909^2=0.0000307146\ldots$ and $t^2-0.909^2+G=0.3515367146\ldots$ lie
strictly on the stated sides of the cutoffs. The models meet the combined estimate for almost
all targets, with arbitrary intervals per cofactor. We claim no preservation of all divisor
statistics in Section~\ref{sec:model}, intermediate large-sieve estimates or identities specific
to the original counting measure. Weighted pairs therefore do not disprove~\eqref{sw:target}.

\section{A Test of the Available Divisor Information}\label{sec:model}
Fix $1/2<b<1$. For each $X$ and $X<N\le 2X$ consider
\begin{equation}\label{test}
 U_N(n,m)=V_X(m)\sum_{\substack{d\mid n,\ f\mid m\\df\le X^b}}a_{N,d,f}(n),\qquad
 \|a_{N,d,f}\|_\infty+\Var(a_{N,d,f})\le (\log X)^C\tau(df)^C .
\end{equation}
Take the norm and variation on $[1,2X]$. The coefficients may depend on $N$, but the prescribed
partner $V_X$ is independent of $N$ and satisfies $|V_X(m)|\le(\log X)^C\tau(m)^C$. We allow
reflection and impose the level on the product of moduli. For $f=1$ examples include a central
divisor sum against $\Lambda,F,E$ or $|E|$. We claim no simultaneous uniformity over all partners.

Write $\mathcal S_N(U)=\sum_{n+m=N,\,(n,N)=1}w(n/N)U(n,m)$ and insert the factor $\rho(n,m)$ to obtain
$\mathcal S_N^\dagger(U)$. Set $C^\dagger(U,V)=\mathcal S_N^\dagger(U(n)V(m))$. Denote the
weighted positive and absolute negative masses of $E(n)E(m)$ by $P^\dagger,D^\dagger$.

\begin{theorem}\label{obstruct}
For each fixed $b$ there exist a symmetric weight $0\le\rho(n,m)\le2$ and a constant $I_b>0$ with the
following properties.
\begin{enumerate}
\item $\rho(p,q)=0$ for every pair of primes.
\item For each fixed $A,D_0,C>0$ and each prescribed partner as above, outside $O(X/(\log X)^{D_0})$
even $N\in(X,2X]$,
\[
 \sup_{(a_{N,d,f})}|\mathcal S_N^\dagger(U_N)-\mathcal S_N(U_N)|
 \ll X/(\log X)^A .
\]
The assertion holds simultaneously for any fixed finite list of such partners and either orientation.
\item Outside a set of the same order,
\[
 P^\dagger=2I_b^2 R_w+O(X/(\log X)^A),\qquad
 D^\dagger=2I_b^2 R_w+O(X/(\log X)^A).
\]
Here $R_w$ is the original, unmodified prime sum. Both masses are therefore of order $M$ for almost all even $N$.
\end{enumerate}
\end{theorem}
Constants may depend on the fixed parameters. One weight works for all $X$ at fixed $b$,
though its positive mass need not stay bounded below as $b\uparrow1$.
Let $\Omega(n)$ count prime factors with multiplicity and put $\lambda(n)=(-1)^{\Omega(n)}$.
The weight $1-\lambda(n)\lambda(m)$ extends Selberg's parity example~\cite{Sel} to pairs,
removing those with $\Omega(n)$ and $\Omega(m)$ of equal parity.
Related factors for shifts occur in~\cite[Section~8]{PM}. For the asymptotic sieve and
parity principle see Bombieri~\cite{Bomb} and Friedlander and Iwaniec~\cite[Chapter~16]{FI},
and for prime-free arrays see Aquila~\cite{Aq}. Our modification keeps both signs of the
composite correlation while excluding prime pairs.

\subsection{A Signed Measure on Lists of Prime Factors}\label{sec:partition}
We use the ordered simplices and the measures $\nu_k$ of Section~\ref{sec:shapes}.

Choose $b<b'<1$ and odd $l\ge3$ large enough to admit positive $x,y_1,\dots,y_l$ summing
to one with $x<\min y_i$ and $x+\max y_i<1-b'$. Take a nonnegative smooth bump of integral one
on a small open patch. A generic choice avoids equal sums of distinct subsets and
subset sums $1/2$, even after grouping. For each partition $\pi$ of $\{1,\dots,l\}$ push the bump measure forward
under the increasing rearrangement of $\big(x,\ (\sum_{i\in B}y_i)_{B\in\pi}\big)$
and multiply by
\begin{equation}\label{partcoef}
 c_\pi=\prod_{B\in\pi}(-1)^{|B|-1}(|B|-1)! .
\end{equation}
Sum these measures. Each map is a full-rank linear projection in simplex coordinates on
the patch. The sum thus has smooth density relative to $\nu$, supported compactly in finitely
many open simplices with coordinates $\ge\gamma_0>0$. Rescale by a positive constant to obtain
a density $\Delta$ with $|\Delta|\le1$. Since $l$ is odd, each contribution on the $k$-factor simplex
has sign $(-1)^k$ wherever nonzero, so there is no cancellation within a simplex.

\begin{lemma}\label{marked}
Let a test depend only on the ordered values in the marked sublist, independently of the positions and
the length of the original list. For any such bounded measurable test supported on sublists of total
sum at most $b'$, its sum over all sublists integrates to zero against $\Delta\,\dd\nu$. This includes
the empty list.
\end{lemma}
\begin{proof}
Fix the coordinates, the marked blocks of labels and whether $x$ is marked. At least two
$y_i$ remain unmarked. Otherwise the omitted total would be at most $x+\max y_i<1-b'$. Partitioning the
remaining labels leaves the marked values fixed. Summing~\eqref{partcoef} over these partitions
gives zero. Indeed $(|B|-1)!$ counts cycles on $B$ of sign $(-1)^{|B|-1}$, so summing the unmarked
factors amounts to summing permutation signs on at least two letters. Integration proves the lemma.
\end{proof}

\paragraph{The first example.}
For $b<2/3$ take $b'<2/3$ and $l=3$. Starting from $(x,y,z,t)$ with $x$ very small and
$y,z,t$ near $1/3$ gives the following lists before scaling.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
List & Coefficient & $e_*$\\
\midrule
$(x,y,z,t)$ & $1$ & $-4x$\\
$(x,u,1-x-u)$ for each $u\in\{y,z,t\}$ & $-1$ each & $0$\\
$(x,1-x)$ & $2$ & $2x$\\
\bottomrule
\end{tabular}
\end{center}
The two- and four-factor contributions cancel exactly. For larger $b$ we use more labels
and the same permutation identity.

Lemma~\ref{marked} gives $\int \Delta e_*\,\dd\nu=0$ since every contributing subset has
sum below $1/2$. The one-block partition contributes a positive semiprime term. Since $e_*$
vanishes on odd lengths and $\Delta$ is positive wherever nonzero on even lengths,
\begin{equation}\label{I}
 I_b:=\int \Delta(e_*)_+\,\dd\nu
     =\int \Delta(-e_*)_+\,\dd\nu>0.
\end{equation}

\paragraph{Passage to integers.}
Evaluate $\Delta(n)$ on the shape of squarefree composite $n$ and set it to zero otherwise.
Using the Liouville function $\lambda$, set
\begin{equation}\label{rho}
 \rho(n,m)=1-\lambda(n)\lambda(m)+\Delta(n)\Delta(m).
\end{equation}
Equal parities give $|\Delta(n)\Delta(m)|$, opposite parities $2-|\Delta(n)\Delta(m)|$.
Thus $0\le\rho\le2$, with zero weight on prime pairs. The cancellation in~\eqref{I} leaves
positive mass on pairs of even lengths. The next two subsections transfer the continuous
projections to integer sums for~\eqref{rho}.

\paragraph{Scope of the model.}
The weight changes individual pair frequencies but asymptotically preserves the specified
divisor statistics and their correlations with a prescribed partner. This gives neither exact
data nor uniformity in $b$. Other tests using both full factor lists could distinguish the
measures.

\subsection{Uniform Fourier Estimates for the Partition Construction}\label{sec:exp}
Write $L_X=\log X$ and choose $b<b_1<b'$. The range $[X/4,2X]$ covers both variables on
the support of $w$. For any interval $J$ therein, real $\theta$ and $d\le X^{b_1}$,
\begin{equation}\label{exp}
 \left|\sum_{dk\in J} f(dk)e(k\theta)\right|
 \ll_{A,b} (X/d)L_X^{-A}\quad
 (f=\lambda\ \text{or}\ \Delta)
\end{equation}
for every fixed $A>0$. For $\lambda$ use complete multiplicativity and apply Davenport's
M\"obius estimate~\cite{shDav} to $\lambda(k)=\sum_{t^2\mid k}\mu(k/t^2)$, splitting at
$t=(X/d)^{1/4}$.

For $\Delta$ only squarefree $d$ with $O_b(1)$ prime factors, each exceeding $X^{\gamma_0/2}$,
contribute. This includes $d=1$. Put $Y=X/d$. Each contributing factorization of $dk$ marks
the positions of the primes of $d$. Since $dk\asymp X$ and $d\le X^{b_1}$, at least one
prime remains. All unmarked primes exceed $X^{\gamma_0/2}$ for large $X$. The densities vanish
at ties because the patches lie in the interior. Even without this, repeated unmarked primes or coincidences with marked primes cost
\[
 \ll YX^{o(1)}
 \left(\sum_{p>X^{\gamma_0/2}}p^{-2}+\sum_{p\mid d}p^{-1}\right)
 \ll YX^{-\gamma_0/2+o(1)}
\]
by counting multiples of $p^2$ or $p$ in the unmarked product. By Dirichlet's theorem write
$\theta=a/q+\theta'$ with $(a,q)=1$, $q\le Q=\lceil Y/L_X^B\rceil$ and $|\theta'|\le1/(qQ)$.
Choose $B$ large in terms of the desired saving and fixed dimension.

\paragraph{Small denominators.}
For $q\le L_X^B$ apply Siegel--Walfisz~\cite[Corollary~11.21, (11.37)]{MV} to each unmarked prime
(see also~\cite[p.~2]{Vau} for the modulus range). In each reduced class replace prime counting
measure by $\dd t/(\ph(q)\log t)$ at total cost $O_A(YL_X^{-A})$.
Indeed, fixing the other variables with product $v$ gives upper endpoint $\le2Y/v$,
at least a fixed power of $X$ for nonempty slices. The smooth density times $e(\theta' k)$
has variation $O(1+L_X^B)$ including endpoints. Extend densities by zero outside their
interior patches to enforce ordering. After partial summation, summing $1/v$ and counting
residue choices cost only fixed powers of $L_X$ since the dimension is bounded. An arbitrarily
large saving in Siegel--Walfisz absorbs these losses.

A product of independent uniform units is uniform. Thus averaging $e(ak/q)$ over all reduced
residue classes in each unmarked variable gives $\mu(q)/\ph(q)$ regardless of the number
of such variables. For fixed marked primes this leaves the continuous integral with phase
$e(\theta' k)$.

Set $u=dk$. At marked positions $i\in S$ put $x_i=\log p_i/\log u$. For unmarked
variables $t_j$ substitute $x_j=\log t_j/\log u$, eliminating one unmarked coordinate
$j_0$ by the sum constraint. The Jacobian gives
\begin{equation}\label{jac}
 \prod_{j\notin S}\frac{\dd t_j}{\log t_j}
 =\frac{\dd u}{d\log u}\,
  \frac{\prod_{j\notin S,\ j\ne j_0}\dd x_j}{\prod_{j\notin S}x_j}.
\end{equation}
Indeed, take logarithms, use $\log u$ as the sum coordinate up to the constant $\log d$,
then scale the free unmarked logarithms by $\log u$. At each $u$ the inner integrals with
density $\Delta$ sum to the projected density of Lemma~\ref{marked} times $\prod_{i\in S}x_i$.
The ordered marked list is independent of the positions and has sum $\log d/\log u<b'$ for
large $X$. By smoothness and Lemma~\ref{marked} the projection vanishes pointwise there,
including the empty list for $d=1$. Thus the main integral vanishes with all logarithmic factors.

\paragraph{Large denominators.}
Suppose $q>L_X^B$. For one unmarked prime, the Vinogradov--Vaughan estimate~\cite[draft, (17.29)]{V}
\[
 \left|\sum_{n\le T}\Lambda(n)e(n\theta)\right|
 \ll (T/\sqrt q+T^{4/5}+\sqrt{Tq})\log^{5/2}(2T),
 \qquad |\theta-a/q|\le q^{-2},
\]
and partial summation give~\eqref{exp}. For two or more unmarked primes separate one prime $s$
from the remaining product $t$. Use dyadic blocks $s\asymp U$, $t\asymp V$, $UV\asymp Y$,
$U,V\gg X^{\gamma_0/2}$. Fixed dimension bounds the multiplicity of $t$. For fixed individual
factors of $t$, the amplitude in $s$ has bounded norm and variation, uniformly in $d$. Cauchy--Schwarz
in $s$, extending to all integers in its block after squaring, gives the squared bound
\[
 \ll U V\left(U+\sum_{1\le h\le 2V}\min(U,\|h\theta\|^{-1})\right)
 \ll (UV)^2\log(2Y)(1/U+1/V+1/q+q/(UV)).
\]
Here $\|\cdot\|$ denotes distance to the nearest integer. Apply partial summation on
intersecting intervals for the first bound. For the second, group $h$ in blocks of length
at most $q/2$, where the points $h\theta$ have spacing $\ge1/(2q)$ modulo one. Large $B$ absorbs
all dyadic and logarithmic losses, proving~\eqref{exp}.

\subsection{From Fourier Bounds to Simultaneous Divisor Tests}\label{sec:tests}
For part 2 of Theorem~\ref{obstruct} it suffices to bound the discrepancy in~\eqref{test}
with multiplier $f_0(n)f_0(m)$ for $f_0=\lambda$ or $\Delta$. The support of $w$ restricts
$n,m$ to $[X/4,2X]$. Absorb $w(n/N)$ into the variation bound.

Impose $(d,f)=1$ since other terms vanish in the reduced sum. Expand coprimality as
$\sum_{r\mid n,\,r\mid m}\mu(r)$ and truncate at $R=L_X^{B_0}$. The absolute tail
summed over $N$ in the interval is
\[
 \ll L_X^{O_C(1)}
 \sum_{r>R}^{2X}\left(\sum_{j\le 2X/r}\tau(rj)^{O_C(1)}\right)^2
 \ll X^2L_X^{O_C(1)}R^{-1/2}.
\]
Here we used $\tau(rj)\le\tau(r)\tau(j)$ and fixed divisor moments. For large $B_0$ Markov's
inequality makes this negligible even after taking the supremum over tests.

For fixed $r\le R$, $d$ and $f\asymp F_1$, let $d'=[d,r]$ and $f'=[f,r]$ denote
least common multiples. Then $(d',f')=r$ and, with $Y=X/d'$, we have $d'\le X^{b_1}$
and $F_1/Y\ll R X^{b-1}$. On the above ranges put $u(k)=f_0(d'k)$ and
$v_f(l)=f_0(f'l)V_X(f'l)$. For each dyadic subinterval $I$ of $1\le k\le2Y$
put $u_I=u\one_I$ and
\[
 S_{I,f}(N)=\sum_{d'k+f'l=N}u_I(k)v_f(l),\qquad
 C_g(t)=\sum_j g(j+t)\overline{g(j)} .
\]
Pad with zeros to the next power of two. Expanding over all integer $N$ gives
\begin{equation}\label{auto}
 \sum_N|S_{I,f}(N)|^2
 =\sum_{h\in\mathbb Z} C_{u_I}((f'/r)h)
       \overline{C_{v_f}((d'/r)h)} .
\end{equation}
This identity retains the spacing of both moduli. Applying a Fourier supremum to each
convolution separately would lose a factor depending on the number of $f$.

By Parseval, \eqref{exp} and $\|u_I\|_2^2\le |I|$, for every fixed $A_1$,
\[
 \sum_t |C_{u_I}(t)|^2
 \le \|\widehat u_I\|_\infty^2\|u_I\|_2^2
 \ll Y^2 L_X^{-2A_1}|I|.
\]
Also $|C_{v_f}(t)|\le\|v_f\|_2^2\ll (X/F_1)L_X^{O(1)}\tau(f)^{O_C(1)}$, where
logarithmic exponents may depend on $B_0,C$. Since $f'/r=f/(f,r)$, each $t\ne0$ has
at most $\tau(r)\tau(|t|)$ representations $t=(f'/r)h$, each with
$\tau(f)\le\tau(r)\tau(|t|)$. Summing~\eqref{auto} over the block in absolute value gives
\[
 \sum_{\substack{f\asymp F_1,\ (d,f)=1\\df\le X^b}}\|S_{I,f}\|_2^2
 \ll L_X^{O(1)}\left(X|I|+\frac{X}{F_1}Y|I|L_X^{-A_1}\right).
\]
The first term comes from $h=0$. For the second, apply Cauchy--Schwarz over $0<|t|\le |I|$
with the Parseval bound and a fixed moment of $\tau(t)$.

Each initial interval uses at most one dyadic interval per scale. Cauchy--Schwarz across
scales followed by summation over all dyadic intervals gives
\[
 \sum_{\substack{f\asymp F_1,\ (d,f)=1\\df\le X^b}}
 \left\|\max_z\left|\sum_{\substack{d'k+f'l=N\\k\le z}}u(k)v_f(l)\right|\right\|_2^2
 \ll L_X^{O(1)}\left(XY+\frac X{F_1}Y^2 L_X^{-A_1}\right).
\]
Handle the coefficients in~\eqref{test} by Abel summation. The $\ell^2_N$ triangle
inequality and Cauchy--Schwarz over $f$ bound the norm of the pointwise block supremum by
\[
 \ll \tau(d)^C L_X^{O(1)}\sqrt X Y
 \left((F_1/Y)^{1/2}+L_X^{-A_1/2}\right).
\]
The first term saves a fixed power of $X$ since $b<1$. Sum over $d$ using
$\sum\tau(d)^C/d\ll L_X^{O_C(1)}$, then over dyadic blocks and $r\le R$. Large $A_1$
gives $O(X^{3/2}L_X^{-A_2})$ for any prescribed $A_2$. Chebyshev's inequality yields
the stated exceptional set. Interchanging arguments proves the reflected case.

\subsection{Positive and Negative Masses in the Modified Sum}\label{sec:balance}
The weights $G_\pm(j)=\Delta(j)(\pm E(j))_+$ are nonnegative and supported on integers
with an even number of prime factors. By~\eqref{rho},
\[
 P^\dagger=C(G_+,G_+)+C(G_-,G_-),\qquad
 D^\dagger=C(G_+,G_-)+C(G_-,G_+).
\]
Each term equals $I_b^2R_w$ to arbitrary logarithmic precision for almost all even $N$.

\paragraph{Matching a prime weight.}
For either sign, uniformly over intervals $J\subset[X/4,2X]$,
\begin{equation}\label{match}
 \sup_{\theta}\left|\sum_{j\in J}(G_\pm(j)-I_b\Lambda(j))e(j\theta)\right|
 \ll_{A,b}XL_X^{-A}.
\end{equation}
Repeat the proof of~\eqref{exp} with $d=1$ and density $\Delta(x)(\pm e_*(x))_+\log j$.
The amplitude is smooth on each patch before taking the positive part, an operation that
preserves the variation bound.
On the major arcs~\eqref{jac} cancels $\log j$, giving by~\eqref{I} the integral
$I_b\int_J e(\theta' u)\dd u$ times $\mu(q)/\ph(q)$, the main term for
$I_b\Lambda$ by Siegel--Walfisz~\cite[Corollary~11.19]{MV}. Increasing $B$ absorbs the extra logarithm on minor arcs. Proper
prime powers contribute negligibly.

By Parseval, convolving the difference in~\eqref{match} with $G_+,G_-$ or $\Lambda$
costs $O_{A,b}(X^{3/2}L_X^{-A})$ in $\ell^2_N$. To include $w(n/N)$ expand $w(u/(N/X))$
on $0\le u\le2$ with period two at $u=n/X$. The coefficients are $O_w((1+|j|)^{-2})$
uniformly in $N$, and modulation translates the frequency. When both weights are chosen
from $G_\pm$, excluding pairs sharing a prime costs $O(X^{1-\gamma_0/2+o(1)})$ pointwise since it divides $N$
and exceeds $X^{\gamma_0/2}$. With a prime weight use the proper-power error, since
a prime in either open support interval cannot divide $N$. Replacing one argument at a
time and applying Chebyshev's inequality gives both formulas in part 3.
Equation~\eqref{sh:smooth} gives its last assertion, completing Theorem~\ref{obstruct}.

\paragraph{Testing the two central cutoffs together.}
Theorem~\ref{obstruct} applies to $C(F,F)$ with $V_X=F$ and the other $F$ expanded
over divisors, and to $C(\Lambda,F)$ and $C(F,\Lambda)$. The model retains all three main
terms while counting no prime pairs. Since $\rho\le2$, the absolute upper bounds of
Theorem~\ref{main} hold within a factor of two, even for subcollections of pairs. These
bounds and the specified divisor tests therefore do not force the excess $P-D$.

Both $\rho$ and $I_b$ depend on $b$. Theorem~\ref{obstruct} gives no uniform estimates
as $b\uparrow1$ or preservation of joint tests using arbitrary information on both full
factorizations.

\subsection{Simultaneous Divisor and Cofactor Estimates}\label{sec:joint}
The same weight passes the combined cofactor test with intervals depending on the target
and individual cofactor. As in Section~\ref{sec:intro}, $\Dcal^\rho$ leaves the comparison
term unchanged.

\begin{theorem}\label{th:joint}
Fix $1/2<b<1$ and a choice of the weight \eqref{rho} as in Section~\ref{sec:partition}.
Dependence on $b$ includes this choice.
For each $0<\epsilon<\al$ and $D_0>0$, outside
$O_{w,b,\epsilon,D_0}(XL_X^{-D_0})$ even $N\in(X,2X]$,
\begin{align}
 \Dcal^\rho(\Lambda+E;2)&\ll_{w,b,\epsilon,D_0} M L^{-\al+\epsilon},
       \label{joint:upper}\\
 \min\{\Dcal^\rho(\Lambda;1),\Dcal^\rho(E;1)\}
      &\ge (1-o(1))M.\label{joint:lower}
\end{align}
These estimates hold in both orientations, with either $L_a(p)$ or $|L_a(p)|$.
They hold simultaneously with parts 2 and 3 of Theorem~\ref{obstruct} for each fixed
choice of exponents and finite list of prescribed partners, allowing the exceptional
set constant to depend also on those data. The weight vanishes on every prime pair.
\end{theorem}
\begin{proof}
Write $n=ap$, $m=N-n$. Since $\lambda(n)=1$ on the support of $L_a(p)$,
$\lambda E=E$ and $\Delta\Lambda=0$, we have
\begin{equation}\label{joint:decomp}
 \rho(n,m)(\Lambda+E)(m)
 =2\Lambda(m)+\Delta(n)(\Delta E)(m)-(1+\lambda(m))\Lambda(m).
\end{equation}
The last term is supported on proper prime powers. Even after the suprema it costs
$O(X^{1/2+o(1)})$ since $\sum_{a\ge2,\,p\ {\rm prime}:\,ap=n}|L_a(p)|=|E(n)|\ll X^{o(1)}$.

For the middle term put $g=(\Delta E)\one_{J_X}$. By Section~\ref{sec:balance},
$\Delta E=G_+-G_-$, so subtracting in~\eqref{match} cancels $I_b\Lambda$ and
gives~\eqref{sw:flatass}. Finitely many fixed lengths give $\|g\|_2^2\ll_b XL_X^2$.
Apply Lemma~\ref{sw:flat} with $D=2$ and $u_a(p)=\one_{ap\in J_X}\Delta(ap)L_a(p)$
or with $|L_a(p)|$ replacing $L_a(p)$. These coefficients are independent of $N$ and
$O_b(L_X)$. For fixed $0<\gamma<\gamma_0$ all prime factors of $ap$ on their support
exceed $X^\gamma$ for large $X$. Thus $a\le2X^{1-\gamma}\le X/L_X^K$ eventually for
each fixed $K$. Counting multiples of prime divisors of $N$ exceeding $X^\gamma$
bounds the cost of restoring coprimality by $O(X^{1-\gamma+o(1)})$. Hence
\[
 \Dcal^\rho(\Lambda+E;2)
 \le 2\Dcal(\Lambda;1)+O_{b,w,D_0}(XL_X^{-2})
\]
outside the stated exceptional set, proving~\eqref{joint:upper} by~\eqref{est:separate}.

For the lower bound take $U=E$ for signed coefficients and $U=|E|$ for absolute coefficients.
Using full intervals and adding rows before taking absolute values gives
\[
 \Dcal^\rho(\Lambda;1)\ge
 \big|C^\dagger(U,\Lambda)-\SG(N)s_N(U)\big|.
\]
On the support of $U(n)$, $\rho(n,m)\Lambda(m)=(1-\lambda(m))\Lambda(m)$.
Thus the proper-power estimate gives $C^\dagger(U,\Lambda)=2C(U,\Lambda)+O(X^{1/2+o(1)})$.
For either $U$, full intervals in~\eqref{est:separate} yield $C(U,\Lambda)=\SG(N)s_N(U)+o(M)$.
Since $w\ge0$ gives $|s_N(U)|\ge|s_N(E)|$, \eqref{sw:first} yields
$\Dcal^\rho(\Lambda;1)\ge(1-o(1))M$. Finally, the triangle inequality gives
\[
 \Dcal^\rho(E;1)\ge
 \Dcal^\rho(\Lambda;1)-\Dcal^\rho(\Lambda+E;2).
\]
This proves~\eqref{joint:lower} without assuming constant sign of $L_a(p)$ along a row.
Take the finite union of exceptional sets, using Theorem~\ref{obstruct} for the divisor
tests, masses and prime pairs.
\end{proof}

\begin{corollary}\label{co:joint}
For this same weight put $\Bcal^\dagger=C^\dagger(A,A)$,
$\Rcal^\dagger=C^\dagger(E,E)-\Bcal^\dagger$, and
$a_b=\sum_{k\in\{2,4\}}\int\Delta e_k\,\dd\nu_k$. In density among even integers,
\begin{equation}\label{joint:targets}
 \frac{\Bcal^\dagger}{M}\longrightarrow a_b^2,\qquad
 \frac{\Rcal^\dagger}{M}\longrightarrow -a_b^2,\qquad
 a_b^2<0.193 .
\end{equation}
In particular the weighted sums fail the first inequality in~\eqref{sw:target}
and satisfy the second in density.
\end{corollary}
\begin{proof}
On the support of $A(n)A(m)$, $\rho(n,m)=\Delta(n)\Delta(m)$. The limits follow from
\eqref{sw:typical} for $\Delta A$ in both slots and Theorem~\ref{obstruct}, which gives
$C^\dagger(E,E)=P^\dagger-D^\dagger=o(M)$ in density.

For $l=3$ in Section~\ref{sec:partition}, \eqref{I} gives $a_b=0$ since the only even
lengths are two and four. For $l\ge5$ each projected list has smallest coordinate
$x<1/(l+1)\le1/6$. Since $0\le\Delta\le1$ on even lengths, the two-factor integral lies
between zero and $2\int_0^{1/6}\dd x/(1-x)=2\log(6/5)$. The four-factor integral is
nonpositive, with magnitude at most $-I_4$ minus the integral of $|e_4|$ where all
coordinates are at least $1/6$.

On this omitted region put $x_i=1/6+y_i/3$ with $y_i\ge0$, $\sum y_i=1$. The ordered
region has volume $1/(27\cdot3!\cdot4!)=1/3888$ in the first three $x$-coordinates.
The arithmetic--geometric mean inequality gives $1/\prod_i x_i\ge256$. By~\eqref{four},
\[
 |e_4|\ge 4\left(\frac16-\frac{(\max_i y_i-1/2)_+}{3}\right).
\]
Under uniform probability on the simplex of the $y_i$, the expected positive part is
$\int_{1/2}^1 4(1-u)^3\dd u=1/16$, since for $u\ge1/2$ the four events $y_i>u$
are disjoint with probability $(1-u)^3$ each. Symmetry preserves the mean on the ordered
region. Thus the omitted integral is at least $256(7/12)/3888=28/729$. The bounds
following~\eqref{eq:cosseries} now give
\[
 |a_b|\le\max\{2\log(6/5),\,0.477278-28/729\}<0.439 .
\]
Squaring proves the claimed bound.
\end{proof}

\section{The Remaining Pointwise Problem}
By Corollary~\ref{co:target} and Theorem~\ref{main}, it suffices to separate the truncated
masses by a fixed positive multiple of $M$ for all sufficiently large even $N$.
Theorem~\ref{typical} controls the full masses in density, and~\eqref{trunc} bounds the discarded
tails uniformly. The combined estimate
\eqref{sw:pointwise} holds pointwise, but the separation in~\eqref{sw:almostrow}
uses averaging. The weight in Theorem~\ref{th:joint} passes both the combined test and the
prescribed divisor tests outside an exceptional set. It removes every prime pair and
fails the first target in density by Corollary~\ref{co:joint}.

For the original counting measure, \eqref{sw:xb}--\eqref{sw:xr} show that it suffices
to prove, for all sufficiently large even $N$,
\[
 X_A+Y_A\le 0.526 M,\qquad X_H-Y_A\le 0.373 M .
\]
Adding cancels $Y_A$ and loses control of the individual errors.
The two uniform inequalities~\eqref{sw:target} remain open.
\appendix

\section{A Sharp Cube-Root Restriction}\label{bal:section}

The parity restriction on $E$ can be exchanged for a restriction on
factor sizes. The following construction concentrates the error in
the Goldbach main term on integers admitting a factorization in which
both factors are at least $N^{1/3}$. It also allows the constant weight on the entire summation interval.

Throughout this section put $X_0=N^{1/3}$, $D_*=N^{5/12}$ and
\begin{align}
 a_d(t)&=\mu(d)\one_{d<X_0}\log(t/d)
       -\sum_{\substack{uv=d\\u,v<X_0}}\mu(u)\Lambda(v),\label{bal:ad}\\
 H^\sharp(n)&=\sum_{\substack{d\mid n\\d\le D_*}}a_d(n),\qquad
 B^\sharp=H^\sharp-\Lambda,\qquad
 B^\circ(n)=B^\sharp(n)\one_{\{\exists\,r,s\ge X_0:\ n=rs\}} .
 \label{bal:weights}
\end{align}
The factors $r,s$ are integers. For $W=w$ or $W=1$, write $C_W$ and
$R_W$ for the reduced correlation and weighted prime sum with this
weight, and $M_W=N\SG(N)\int_0^1 W(t)\dd t$.

\begin{theorem}\label{bal:thm}
For every sufficiently large even $N$,
\begin{equation}\label{bal:main}
 R_W=M_W+C_W(B^\circ,B^\circ)
             +O_W\left(\frac{\SG(N)N}{L^2}\right).
\end{equation}
Before imposing the factorization restriction one has
$R_W=M_W+C_W(B^\sharp,B^\sharp)+O_{W,A}(NL^{-A})$
for every fixed $A>0$. Moreover, for the original weight $w$,
uniformly in $N^{9/20}\le K\le N^{11/20}$,
\begin{equation}\label{bal:direct}
 C_w(H^\sharp,Y_K)=O_{w,A}(NL^{-A}),\qquad
 T_K=-C_w(B^\sharp,Y_K)+O_{w,A}(NL^{-A}).
\end{equation}
\end{theorem}

\subsection{The Divisor Averages}
We prove Theorem~\ref{bal:thm} in three steps. First we evaluate the correlations without the
factorization restriction. We then classify the integers that lack the required split and estimate the
change in the two-variable sum.

Uniformly for $1\le t\le N$ and $Q\le N^2$, one has
\begin{align}
 U_Q(t)&=\sum_{\substack{d\le D_*\\(d,Q)=1}}\frac{a_d(t)}d
       =\frac Q{\ph(Q)}+O_A(L^{-A}),\label{bal:U}\\
 V_N(t)&=\sum_{\substack{d\le D_*\\(d,N)=1}}\frac{a_d(t)}{\ph(d)}
       =\SG(N)+O_A(L^{-A}).\label{bal:V}
\end{align}
To prove these, use either
\[
 b(u)=\frac{\mu(u)\one_{(u,Q)=1}}u,\qquad
 b(u)=\frac{\mu(u)\one_{(u,Q)=1}}u
             \prod_{\substack{p\mid u\\p\nmid v}}\frac p{p-1}
\]
with any integer $v\ge1$. Write
$\sum b(u)u^{-s}=G(s)/\zeta(1+s)$ for $\Re s>0$.
At $p\mid Q$ the local factor of $G$ is $(1-p^{-1-s})^{-1}$.
Elsewhere it is one except in the second case with $p\nmid v$,
when it is $(1-p^{-s}/(p-1))/(1-p^{-1-s})$.
For $\rho=1/\log L$ the coefficients of $G$ satisfy
$\sum_j |g(j)|j^\rho\ll(\log L)^{O(1)}$, uniformly in $v$.
Indeed the local absolute sums away from $Q$ are $1+O(p^{-2+\rho})$.
For $p\mid Q$ use $p^\rho\le e$ up to $L$ and at most
$2L/\log L$ remaining primes.

For $N^{1/12}\le Y\le N$, convolution with $\mu(k)/k$ now gives
\begin{equation}\label{bal:means}
 \sum_{u\le Y} b(u)\ll_A L^{-A},\qquad
 \sum_{u\le Y} b(u)\log u=-G(0)+O_A(L^{-A}).
\end{equation}
For $j\le\sqrt Y$ use the classical prime number theorem with its
zero-free region to evaluate the two sums over $k\le Y/j$ with
weights $\mu(k)/k$ and $\mu(k)\log k/k$. Their limiting values are
$0$ and $-1$ from the expansion of $1/\zeta(1+s)$ at zero, and the
errors save every fixed power of $L$. The tail is
$O(L^2Y^{-\rho/2}(\log L)^{O(1)})$. The same argument allows strict
endpoints. The first term of~\eqref{bal:ad} thus gives the main
terms in~\eqref{bal:U} and~\eqref{bal:V}, using $v=1$ in the second
case. For the second term fix $v<X_0$ first and use
\[
 \frac1{\ph(uv)}=\frac1{\ph(v)u}
            \prod_{\substack{p\mid u\\p\nmid v}}\frac p{p-1}.
\]
The conditions $u<X_0$, $u\le D_*/v$ leave a cutoff at least $N^{1/12}$.
The unlogged estimate in~\eqref{bal:means} suffices since
$\sum_{v\le N}\Lambda(v)/\ph(v)\ll L^2$.

The norm plus total variation of $a_d$ on $[1,N]$ is $O(L)$.
Apply maximal Bombieri--Vinogradov~\cite[Theorem~3.4, p.~35]{Ford} in the class
$N\bmod d$. Passing from prime counts to the logarithmic weight by partial
summation costs an extra factor $O(L)$ in the error. Proper prime powers over
all these moduli cost at most $O_W(D_*\sqrt N L^3)=O_W(N^{11/12+o(1)})$. Thus
\begin{equation}\label{bal:mixed}
 C_W(H^\sharp,\Lambda)
 =\int_1^{N-1} W(t/N)V_N(t)\dd t+O_{W,A}(NL^{-A})
 =M_W+O_{W,A}(NL^{-A}).
\end{equation}
Here $(d,N)=1$ is necessary, and deleting prime powers of primes
dividing $N$ costs at most $O_W(D_*L^3)$. Reflection gives the other
order. For $d\mid n$, $f\mid N-n$ we need $(df,N)=(d,f)=1$.
Each such pair specifies one class modulo $df$. Inclusion-exclusion
over divisors of $N$ and partial summation give
\begin{align*}
 C_W(H^\sharp,H^\sharp)
 &=\frac{\ph(N)}N\int_1^{N-1}W(t/N)
   \sum_{\substack{d\le D_*\\(d,N)=1}}
    \frac{a_d(t)}d U_{Nd}(N-t)\dd t
    +O_W(D_*^2\tau(N)L^2)\\
 &=M_W+O_{W,A}(NL^{-A}).
\end{align*}
In the last step \eqref{bal:U} changes the outer denominator to
$\ph(d)$ after multiplication by $\ph(N)/N$.
The absolute outer sum is $O(L^2)$, so \eqref{bal:V} applies.
Expansion of $C_W(B^\sharp,B^\sharp)$ proves the unrestricted
formula, since $C_W(\Lambda,\Lambda)=R_W+O_W(N^{1/2}L^3)$. For $W=1$ the
reduced condition also omits the possible diagonal $p=q=N/2$, of cost $O(L^2)$.

For~\eqref{bal:direct} replace the second $H^\sharp$ in this
progression calculation by $m\mapsto F_{m/K}(m)$. Its coefficients
$\mu(f)(\log(m/(Kf)))_+$ have norm plus variation $O(L)$ and
$f\le N^{11/20}$. Since $m/K\gg N^{9/20}$ on the support of $w$,
\eqref{bal:means} gives the same inner main term as~\eqref{bal:U}.
Summing the errors in the progressions gives a bound of
\[
 O_w\big(D_*N^{11/20}\tau(N)L^2\big)=O_w\big(N^{29/30+o(1)}\big).
\]
Subtract the mixed sum in~\eqref{bal:mixed} and use $Y_K(m)=F_{m/K}(m)-\Lambda(m)$.
Finally $C_w(\Lambda,Y_K)=T_K+O_w(N^{1/2+o(1)})$ by counting proper
prime powers and using $|Y_K(m)|\ll L\tau(m)$. A prime strictly
between $N/3$ and $N/2$ cannot divide $N$. On this interval
$B^\sharp$ vanishes on primes since $D_*<N/3$ and $a_1(t)=\log t$.
Thus the first argument of the second correlation in~\eqref{bal:direct}
is supported on composites.

\subsection{The Exceptional Triples}

Call $n=rs$ a split if $r,s\ge X_0$. We classify integers without a
split in $N/L^{20}\le n\le N$. For $d<X_0$,
\begin{equation}\label{bal:small}
 a_d(t)=\mu(d)\log t ,
\end{equation}
since $\sum_{uv=d}\mu(u)\Lambda(v)=-\mu(d)\log d$.
If a prime $q\ge X_0$ divides $n$, write $n=qs$ with $s<X_0$.
Then $q>X_0^2/L^{20}>D_*$ and every divisor up to $D_*$ divides $s$.
By~\eqref{bal:small}, $H^\sharp(n)=(\log n)\sum_{d\mid s}\mu(d)$,
which equals $\Lambda(n)$ also when $s=1$.

Suppose all the primes of $n$ are below $X_0$. Multiply them in
decreasing order, with multiplicity, until the product first reaches
$X_0$. The product must exceed $n/X_0\ge X_0^2/L^{20}$, so the last
prime used is greater than $X_0/L^{20}$. The first two primes $p,q$
therefore already cross the threshold. Write $n=pqr$ with
$X_0/L^{20}\le r<X_0$. Each divisor $v\mid r$, $v\le\sqrt r$, satisfies
$pv<X_0$ since $n/(pv)=qr/v\ge q\sqrt r>X_0$ and a split is excluded. Thus $v<L^{20}$. If every prime factor of
$r$ were at most $\sqrt r$, multiplying them until first reaching
$L^{20}$ would give a divisor between $L^{20}$ and $L^{40}<\sqrt r$.
Hence $r=hs$ for a prime $h>\sqrt r$ and $s<L^{20}$. It follows that
$h>X_0/L^{40}$, all pair products among $p,q,h$ exceed $D_*$, and
$ps,qs,hs<X_0$ by the absence of a split. Each divisor up to $D_*$
is a divisor of $s$ or such a divisor times one distinct prime from
$p,q,h$. Hence by~\eqref{bal:small},
\[
 H^\sharp(n)=(1-\omega(pqh))(\log n)\sum_{d\mid s}\mu(d).
\]
Subtract $\Lambda(n)$ to obtain $B^\sharp(n)$. If $s>1$, both terms
vanish since $s<L^{20}<h$. For $s=1$ the values of $B^\sharp(n)$
are $-2\log n$ for three distinct primes, $-\log n$ for exactly two
distinct primes and $-\log p$ for $n=p^3$.

Let $\mathcal T$ be the set of products of three distinct primes from
$[N^{1/4},X_0)$ and $J(n)=\one_{\mathcal T}(n)\log n$. Each such product
lacks a split. Thus $B^\circ=B^\sharp+2J$ apart from the initial
range $n<N/L^{20}$ and triples with a repeated prime. In a correlation
with any of these weights, the latter cost $O_W(N^{2/3+o(1)})$ by
counting the two free primes. For the initial range use
$|B^\sharp|+|B^\circ|+|J|\ll L\tau(n)$, Cauchy--Schwarz and
$\sum_{j\le y}\tau(j)^2\ll y\log^3(2y)$ to get $O_W(NL^{-5})$.

\subsection{Removing the Triples}

For $(d,N)=1$ put
\[
 r_d=\sup_{t\le N}\left|
 \sum_{\substack{n\in\mathcal T,\ n\le t\\ n\equiv N\bmod d\\(n,N)=1}}1
 -\frac{|\mathcal T\cap[1,t]|}{\ph(d)}\right| .
\]
For each $A>0$,
\begin{equation}\label{bal:trip}
 \sum_{\substack{d\le D_*\\(d,N)=1}}r_d\ll_A NL^{-A}.
\end{equation}
To see this, first keep $n\ge N/L^{A+30}$ and use
Lemma~\ref{sw:disp} on successive dyadic intervals $Y/2<n\le Y$,
with the parameter $Y$ in place of $N$. Split off the largest prime
from each triple. For fixed product of the smaller two the
restrictions on this prime are interval conditions.
Both variables exceed $N^{1/4}$ up to endpoints and
$D_*\le\sqrt Y/(\log Y)^B$ for every fixed $B$ and large $N$.
After summing over blocks, the remaining smaller
products cost $O_A(NL^{-A})$ by counting all integers in the
progressions and summing $1/\ph(d)$ over $d\le D_*$.
Enforcing $(n,N)=1$ costs $O(N^{3/4+o(1)})$ by counting multiples
of primes $p\mid N$ above $N^{1/4}$, with at most $\tau(N-n)$ moduli
for each product. Dropping $(n,d)=1$ in the principal terms costs
$O(|\mathcal T|LN^{-1/4})$, since for $p\mid n\in\mathcal T$
the sum of $1/\ph(d)$ over $p\mid d$, $d\le D_*$, is $\ll L/(p-1)$.
This proves \eqref{bal:trip}.

The prime number theorem gives $|\mathcal T|\ll N/L^3$.
Partial summation in~\eqref{bal:trip} against the functions
$W(n/N)(\log n)a_d(N-n)$, of norm plus variation $O_W(L^2)$, yields
\[
 C_W(J,H^\sharp)=
 \sum_{n\in\mathcal T}W(n/N)(\log n)V_N(N-n)+O_{W,A}(NL^{-A})
 \ll_W \SG(N)N/L^2 .
\]
For the correlations with $\Lambda$ and $J$ we sieve $N-n$ up to
$y=N^{1/100}$. On reduced pairs use the upper sieve square for
$p\le y$, $p\nmid N$, with $g(p)=1/(p-1)$ and coefficient support
up to $y^4$. Its expansion has coefficients bounded by $\tau(d)^2$
and support $d\le y^8<D_*$. By Cauchy--Schwarz and~\eqref{bal:trip},
\[
 \sum_{\substack{d\le D_*\\(d,N)=1}}\tau(d)^2 r_d
 \ll_A NL^{-A},
\]
since $r_d\ll N\tau(d)/d$ and
$\sum_{d\le D_*}\tau(d)^5/d\ll L^{O(1)}$.
The number of surviving reduced pairs with $n\in\mathcal T$ is thus
\[
 \ll |\mathcal T|\prod_{\substack{p\le y\\p\nmid N}}
       \left(1-\frac1{p-1}\right)+O_A(NL^{-A})
 \ll \SG(N)N/L^4
\]
by Mertens' theorem. This covers every $N-n\in\mathcal T$ and every
prime $N-n>y$. The omitted small primes and proper prime powers cost
$O_W(N^{1/2}L^3)$ in the weighted correlation. Hence
$C_W(J,\Lambda)+C_W(J,J)\ll_W\SG(N)N/L^2$. The same estimates hold
in the reverse order by reflection. Expanding the correlation of
$B^\sharp+2J$ proves \eqref{bal:main}.

\subsection{The Cost of Excluding Factorizations}

Let $I_0=[N/2,N]$ and $k\ge1$ be fixed. Consider the class of
divisor sums
\begin{equation}\label{bal:class}
 P(n)=\sum_{\substack{d\mid n\\d\le D_0}}P_d(\log n),
 \qquad \deg P_d\le k,\qquad
 P(p)=\log p\quad(p\in I_0\text{ prime}).
\end{equation}
The coefficients may depend on $N$ without any size restriction.
Let $\mathcal E_\beta(P)$ sum $|P(n)|$ over squarefree composites
$n\in I_0$ having no factorization $n=rs$ with $r,s\ge N^\beta$.

\begin{theorem}\label{bal:extremal}
Uniformly for $X_0\le D_0\le X_0^2/2$, for all sufficiently large $N$,
\begin{align}
 \min_P\mathcal E_{1/3}(P)
 &=2\sum_{\substack{p<q<r<X_0\\pqr\ge N/2}}\log(pqr)
   =(9V+o(1))\frac{N}{L^2},\label{bal:exact}\\
 V&=1-\tfrac12\big(1+\log 2+\tfrac12(\log 2)^2\big).\notag
\end{align}
For fixed $\beta>1/3$ and $\theta<2/3$, if $1\le D_0\le N^\theta$,
then $\mathcal E_\beta(P)\gg_{k,\theta,\beta} N$ for every $P$
in~\eqref{bal:class}.
\end{theorem}
\begin{proof}
Set $P_d=0$ for $d>D_0$. Interpolation on primes forces $P_1(t)=t$.
For a prime $p\in[X_0/2,X_0)$ put
$e_p(t)=t+P_p(t)$ and $M_p=\max_{t\in\log I_0}|e_p(t)|$.
If $q$ is prime and $pq\in I_0$, then $q>X_0^2/2\ge D_0$, so
\begin{equation}\label{bal:semi}
 \sum_{\substack{q\ {\rm prime}\\pq\in I_0}}|P(pq)|
 \gg_k \frac{N}{pL}M_p .
\end{equation}
Indeed Markov's polynomial inequality bounds $|e_p'|$ by $O_k(M_p)$
on the interval of length $\log2$. Thus $|e_p|\ge M_p/2$ on a
subinterval of length bounded below in terms of $k$, and the prime
number theorem applies uniformly to the corresponding interval of $q$.

Let $S_2$ be the sum on the left of~\eqref{bal:semi} over these $p$.
It counts each semiprime once. Every triple of~\eqref{bal:exact} has
all its primes above $X_0/2$ and all pair products above $X_0^2/2$.
At $t=\log(pqr)$ we have
$P(pqr)=e_p(t)+e_q(t)+e_r(t)-2t$.
A fixed $p$ occurs in $O(X_0^2/L^2)=O(N/(pL^2))$ triples.
Thus for a constant $C_k>0$ their absolute mass $S_3$ satisfies
\[
 S_3+(C_k/L)S_2
 \ge 2\sum_{\substack{p<q<r<X_0\\pqr\ge N/2}}\log(pqr).
\]
Both families lack a split, and the coefficient of $S_2$ is less
than one for large $N$. Equality in the asserted minimum is attained by
$P(n)=(\log n)\sum_{d\mid n,\,d<X_0}\mu(d)$.
Indeed the classification above applies on $I_0$. With all prime
factors below $X_0$, the first two have product $>X_0^2/2$, so $p>X_0/2$
and $ps<X_0$ forces $s=1$. In the case of a prime $q\ge X_0$ the
M\"obius sum vanishes on every composite without a split.
For the asymptotic rescale all three primes by $X_0$. The prime number
theorem gives density $(3X_0/L)^3$ in the unit cube on the region of
coordinate product at least $1/2$, whose volume is
$\int_0^{\log2}t^2 e^{-t}\dd t/2=V$. Ordering contributes $1/6$,
repetitions are negligible, and $\log(pqr)\sim L$.

Finally choose
\[
 0<\xi_1<\min\{\beta-1/3,(2/3-\theta)/3,1/30\}.
\]
Use primes $p$ in $[N^{1/3-\xi_1},N^{1/3+\xi_1}]$ in~\eqref{bal:semi}.
The other prime still exceeds $D_0$, and each semiprime is excluded
at exponent $\beta$. Triples with all primes in this band are also
excluded, with every pair product above $D_0$. There are
$\gg_{\xi_1} N/L$ squarefree such triples in $I_0$. To see this, take
two distinct primes in the narrower band with $\xi_1/4$ in place of
$\xi_1$, then the third in $[N/(2pq),N/(pq)]$. The last interval is
inside the full band for large $N$. The prime number theorem gives
$\gg N/(pqL)$ choices after removing repetitions, and the sum of
reciprocals of primes in the narrower band is bounded below in terms
of $\xi_1$. Each triple is counted at most six times. Each fixed $p$
occurs in $O_{\xi_1}(N/(pL))$ triples by summing the corresponding upper
bound over $q$ in the full band. The same triangle inequality gives
$S_3+C_{k,\xi_1}S_2\gg_{\xi_1} N$ for these families, proving the claim.
\end{proof}

Theorem~\ref{bal:extremal} concerns the absolute mass of a single
divisor sum on the excluded set. It places no lower bound on a signed
correlation with a second weight.

\section*{Declarations}
AI systems were used extensively in drafting the manuscript, developing arguments
and checking proofs and references. Responsibility for the mathematical
statements and their verification rests with the author.

\phantomsection

\end{document}